\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,array,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hmargin=1.15in,vmargin=1.11in]{geometry}
\usepackage{etoolbox,afterpage}
\makeatletter
\patchcmd{\@setauthors}{\MakeUppercase{\authors}}{\normalfont\small\authors}{}{\PackageError{author}{The author block could not be set}{}}
\makeatother
\usepackage{refcount}
\usepackage[hidelinks,bookmarksnumbered,bookmarksdepth=3,linktocpage=true]{hyperref}
\hypersetup{pdftitle={Parameter walls and spherical cell modules in affine type C},pdfauthor={Yifeng Zhang}}
\allowdisplaybreaks[2]
\newcommand{\roomfor}[1]{\par
 \ifdim\pagetotal<\pagegoal
  \ifdim\dimexpr\pagegoal-\pagetotal\relax<#1\baselineskip\relax
    \newpage
  \fi
 \fi}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}

\newcommand{\ba}{\mathbf a}

\newcommand{\Mat}{\operatorname{Mat}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexa}[1]{\href{https://hexagonmath.org/#1}{Hexagon:#1}}
\title[Parameter walls in affine type $C$]{Parameter walls and spherical cell modules\\in affine type $C$}
\author{Yifeng Zhang\\
School of Mathematical Sciences \\
South China Normal University \\
{\tt calvinz314159@gmail.com}}

\date{}
\begin{document}
\begin{abstract}
The affine Hecke algebra of type $\widetilde C_n$ with $n\ge2$ has end weights $b,c$ and a common interior weight $a$.
Its spherical algebra at an end vertex has a canonical basis indexed by partitions with at most $n$ parts.
For positive ordered weights, we determine the least spherical basis arrangement and characterize its two-column wall detectors.
Using the affine cell properties, we classify the end-row right cells and prove that their wall extensions remain nonsplit after specialization at \(1\) over any field.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:introxiii}
A question of Bonnaf\'e \cite{BonSemi} asks how the
Kazhdan--Lusztig cells of a Coxeter group vary with the
parameters of its Hecke algebra. The cells are defined
by multiplication in a canonical basis
\cite{KL,LusztigBook,BonBook}. Three kinds of information
can change as the parameters vary. One can ask for the
partition into cells, the multiplication at the leading
degree of a cell, or the Laurent coefficients of individual
basis elements. We study these questions on a parabolic
row and its spherical algebra in affine type $C$.

In root rank two Guilhot determined the cell partitions
\cite{Guilhot}, and Guilhot and Parkinson proved Lusztig's
properties at positive parameters \cite{GPC}. In higher
rank the geometry and the based ring of the lowest cell
are studied in \cite{GuilCount,XieAff}, and the lowest
two-sided ideal is affine cellular \cite{GuilIdeal}.
Bonnaf\'e and Guilhot \cite{BGasym} relate the lowest cell
to the partition near a parameter with zero coordinates.
We determine the sharp perturbation bounds in affine
type $C$ and show that a single integer bound can fail
in a non-Archimedean ordered group. For assertions using Lusztig's properties in
arbitrary affine rank we use Tang's preprint
\cite{TangAff} and the ordered comparison in
\cite{SeriesII,SeriesIII}.

The two finite end parabolics are signed permutation
groups. Their asymptotic cells and the changes at finite
walls are described in
\cite{BI,BonnafeAsym,BonnafeCells,BonnafeErratum,GeckRelative,ZS}.
For the finite order and integral filtrations see
\cite{ZOrder,ZFinite}. In the affine group,
\cite[(5.4), Lemmas~5.3 and~5.6, Theorem~5.7 and
Corollary~5.8]{ZAffine} gives a filtration by the support
size of the translation and the sharp positive bound
for each support ideal. The comparison at a zero middle
weight in \cite[Theorems~7.4 and 7.7]{ZAffine} gives a
refinement criterion in one direction and sufficient
conditions for augmented integral filtrations. We give
a single pair of indices detecting a crossing at each
cut throughout the complementary range. This leads to
necessary and sufficient refinement conditions on each
support size. The parabolic row studied
below lies entirely in the full-support set, so its
positive walls require a finer analysis.

For the spherical algebra we use the Macdonald formula
in Parkinson's normalization \cite{Park}. Knop
\cite[Theorem~6.2]{Knop} identifies spherical canonical
elements with Weyl characters under a condition on the
two end parameters. We compute the canonical elements
on the other side by successively evaluating variables,
obtaining a sequence of character rings and explicit
integral lifts. For the full affine group a finite
arrangement controls the cell partitions, but no finite
arrangement gives simultaneous Laurent formulas for
all canonical elements in this type
\cite[Theorems~4.44 and 5.13]{SeriesXII}.
For the spherical elements such formulas do exist.
The proof uses only the spherical transform and
triangularity of the canonical basis.

Let $W$ have type $\widetilde C_n$, $n\ge2$, with generators
$s_0,\ldots,s_n$ in diagram order. Give them weights
$b,a,\ldots,a,c$ in a totally ordered abelian group, with
$a,b,c>0$. Put $\delta=c-b$ and let $w$ be the longest
element of $\langle s_0,\ldots,s_{n-1}\rangle$. The
\emph{parabolic row} consists of the elements admitting
a reduced expression starting with $w$. In alcove coordinates
$u_1,\ldots,u_n$, the generator $s_0$ sends $u_1$ to $1-u_1$,
the generators $s_i$ for $0<i<n$ interchange $u_i,u_{i+1}$,
and $s_n$ negates $u_n$. Write $l(x)$
for the number of coordinates greater than $1$ on the
alcove $x\mathfrak a$, where
$\mathfrak a=\{1/2>u_1>\cdots>u_n>0\}$. Right cells
are classes of mutual reachability by right multiplication
in the canonical basis. The spherical canonical elements
are indexed by partitions $\lambda_1\ge\cdots\ge\lambda_n\ge0$.
A formula on a facet of a hyperplane arrangement gives
each coefficient by a Laurent polynomial in the three
independent parameters, evaluated at any weight with
the prescribed signs. A label detects a wall if no single
Laurent formula for its canonical element works near a
generic point of that wall. For ordered weights, comparing
$\delta/a$ with $p/q$ for integers $p,q$ with $q>0$ means
comparing $q\delta$ with $pa$.

\begin{theorem}\label{th:overviewXIII}
A finite arrangement gives Laurent formulas for the entire
spherical basis, independently of the affine cell properties. The least arrangement is determined by
the labels with $\lambda_1\le n-1$. Every label with
$n-1$ nonzero parts detects both $\delta=0$ and $\delta=2a$.
The union of the other walls detected by these labels is
\[
                (k-t)\delta=2ka,\qquad 1\le t<k\le n-1,\quad t,k\in\Z .
\]
For a coprime pair $(k,t)$ the label
$(2^j,1^{n-1-j},0)$, $0\le j\le n-1$, detects the change
exactly when $k-t+1\le j\le 2n-1-k-t$. For $n\ge5$ the least arrangement for
the whole basis in $4a<\delta<(4+2/(n-3))a$ consists of
\[
 \delta=(4+2/D)a,\qquad
 n-2\le D\le n-3+\lfloor(n-1)/2\rfloor,\quad D\in\Z .
\]
All labels with $\lambda_1\le2$ have a single formula
there. At the wall indexed by $D$, the minimum number of
boxes in a detecting partition is $D+n$. Every partition
attaining this minimum has first part three.

For the cell statements use {\rm(H1)--(H3)} of
Sections~\ref{sub:properties} and~\ref{sub:affinput}.
Put $r=n-\#\{0\le j<n:\delta>2ja,\ j\in\Z\}$. Two
elements $x,y$ of the parabolic row belong to the same
right cell if and only if
\[
                     \max(r,l(x))=\max(r,l(y)).
\]
The cells form a chain, with larger indices lower.
At $\delta=2(n-r)a$ with $1\le r\le n$, the right cell
module for $l(x)\le r$ has a two-step filtration. Its
submodule and quotient are obtained by evaluating at
the wall the common Laurent models of the cell modules
for $l(x)=r$ and $l(x)<r$, respectively, in the adjacent
region of index $r-1$ with $\delta>2(n-r)a$.
After setting the Hecke parameters to $1$ this extension
is nonsplit over the group algebra of the translation
lattice over every field.
\end{theorem}

Section~\ref{sec:preXIII} fixes the normalization, the
cell-theoretic inputs and the spherical transform.
Section~\ref{sec:middle} treats the zero middle weight
and tied positive ends. It gives the crossing criteria
and determines the integral extension at tied ends.
At tied ends we deduce the row bound from finite
parabolic generation. Section~\ref{sec:spherical}
gives a second proof. It starts with the spherical evaluations,
derives the entire row partition and its integral
filtration, and gives a finite test for the walls of the
spherical basis. It ends with exact descriptions of the
walls for one lift, the labels that detect them and the
minimum sizes of the partitions needed just above $\delta=4a$.

\section*{Declaration of AI use}
\begingroup\small
\interlinepenalty=10000
During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.
\par\endgroup

\section{Preliminary}\label{sec:preXIII}
\subsection{Weights, cells and their modules}\label{sub:weight}
Let $(W,S)$ be a Coxeter system, with $S$ finite unless a
reflection subgroup is under discussion. Write $m_{st}$ for
the order of $st$, $\ell$ for length, $\le$ for Bruhat order
and $W_K$ for the parabolic subgroup generated by $K\subset S$.
We call $K$ spherical if $W_K$ is finite and then
write $w_K$ for its longest element. The spherical rank
is the largest cardinality of a spherical subset of $S$. A dot
between factors indicates addition of lengths. A prefix, suffix
or factor is understood in a reduced expression, so $u$ is a
factor of $w$ if $w=x\cdot u\cdot y$ for some $x,y$. Write
$\mathcal L(w),\mathcal R(w)$ for its left and right descent
sets, given by the simple reflections decreasing length on the
respective sides. Every finite subgroup is contained in a
conjugate of a finite standard parabolic
\cite[Proposition~29]{Cass}. We use the exchange condition, the word property, parabolic
factorization and the following facts
\cite[Chs.~1--2]{BjBr}, \cite[\S1]{BonDyer}. A descent set
generates a finite parabolic, and the longest word of any
subset of the left descents is a prefix. The element $u$ is
shortest in $W_Ku$ precisely if it has no left descent in
$K$. If $u$ has none but $uq$ does for $q\in S$, then
$uq=pu$ for some $p\in K$ and $\ell(uq)=\ell(u)+1$.
Ordering by prefixes gives the right weak order.

Let $\bar S$ be the set of $W$-conjugacy classes in $S$.
They are the components obtained by joining pairs with finite
odd exponent. Put $\Lambda=\Z[\bar S]$ as a free abelian
group, with basis elements $\bar s$. A weight $L$ is a
homomorphism from $\Lambda$ into a totally ordered abelian
group. Write $L(s)=L(\bar s)$ and extend to $W$ by adding
along a reduced word. Replace the target by the image
$\Gamma_L$ without changing the cells
\cite[Proposition~2.2]{BonSemi}. An integral weight takes
values in $\Z$. Positive and nonnegative refer to the values
on $S$, and the zero set is $\{s:L(s)=0\}$.

Put $A_L=\Z[\Gamma_L]$, now the group ring with monomials
$v^g$. The Hecke algebra $\HH_L$ has standard basis $T_w$,
length-additive products $T_xT_y=T_{xy}$, and
$T_s^2=1+(v^{L(s)}-v^{-L(s)})T_s$. The bar involution sends
$v^g$ to $v^{-g}$ and $T_w$ to $T_{w^{-1}}^{-1}$.
Use the bar-fixed basis
\[
       C_w=T_w+\sum_{y<w}p_{y,w}T_y,\qquad
       p_{y,w}\in\bigoplus_{g<0}\Z v^g,\qquad
       C_x C_y=\sum_z h_{x,y,z} C_z .
\]
This is the negative-power convention of
\cite[\S\S3--6]{LusztigBook}, \cite[\S1]{BonSemi}.
The $A_L$-linear anti-involution $*$ inverts indices of
either basis. The standard trace $\tau(T_w)=\delta_{w,1}$
satisfies $\tau(T_xT_y)=\delta_{x,y^{-1}}$.
Superscripts or subscripts specify the weight when necessary.

The left preorder $\leq_L$ is generated by $z\leq_L y$
if $h_{x,y,z}\ne0$ for some $x$. The subscript here denotes
the side. Use $\leq_R$ for right multiplication and
$\leq_{LR}$ for the preorder generated by both. One may
use simple generators, since they generate the algebra.
Mutual reachability defines the left, right and two-sided
cells. Write $\sim_\bullet^X$ for the equivalence at weight
$X$, with $\bullet=L,R,LR$. A lower set contains all
predecessors of its members. We write $\HH_L[E]$ for the canonical span of
an index set $E$. For a lower set this is an ideal on the
chosen side. For a cell $E$ the module $V_E^X$ is the
quotient of its weak lower span by its strict lower span.
It has basis indexed by $E$. A two-sided section carries
two actions and an internal multiplication. Augmentation
$v^g\mapsto1$ gives the group ring $\Z W$ and the integral
module $\widehat V_E^X$. See \cite[\S8]{LusztigBook} and
\cite[\S2]{BonSemi}.

Leading words give $x\cdot y\le_R x$ and $x\cdot y\le_L y$.
Suppose $L$ is positive. We recall the right cover formula
\cite[(2.2)]{SeriesII}. For $ys<y<w<ws$ with
$\ell(w)=\ell(y)+1$, put $c=L(w)-L(y)$. Then
\begin{equation}\label{eq:covercoef}
 [C_y](C_w C_s)=
 \begin{cases}
  0& L(s)<c,\\
  1& L(s)=c,\\
  v^{L(s)-c}+v^{c-L(s)}& L(s)>c .
 \end{cases}
\end{equation}
The left version follows by inversion.
More generally, when
$sy>y$ and all weights are positive, the top term
in $C_sC_y$ is $C_{sy}$. The only other terms have
indices $z<y$ with $sz<z$. In descending Bruhat order
the coefficient $M^s_{z,y}$ is the unique bar-fixed
polynomial with the same nonnegative part as
\begin{equation}\label{eq:Msimple}
       v^{L(s)}p_{z,y}-
       \sum_{\substack{z<t<y\\st<t}} M^s_{t,y}p_{z,t}
\end{equation}
by the canonical multiplication formula of Lusztig. Each constant term
is used once in completing the polynomial by bar.
The exponents of $M^s_{z,y}$ are strictly between
$-L(s)$ and $L(s)$, by this rule and descending
induction, as in \cite[Proposition~6.4]{LusztigBook}.
By \cite[\S\S4--5]{LusztigBook} the recursion for $p_{z,w}$
uses only bar coefficients within $[z,w]$. For a simple reflection $s$ we have $C_s=T_s+v^{-L(s)}$ at positive weights,
and for $sx<x$ we have $C_sC_x=(v^{L(s)}+v^{-L(s)})C_x$
\cite[\S6]{LusztigBook}.

At positive weights the right descent set is constant on a left cell
\cite[\S8.6]{LusztigBook}. Changing signs on any set of
weight classes gives an isomorphism $T'_s\mapsto\epsilon_s T_s$,
where $\epsilon_s=-1$ on the changed classes and $1$ elsewhere.
It takes $C'_w$ to $\epsilon_w C_w$ for the resulting sign
character and commutes with $*$. Thus the preorders are
unchanged, and one twists each external action accordingly
\cite[Proposition~2.4 and Corollary~2.5]{BonSemi}.

\subsection{The leading ring and the integral hypothesis}\label{sub:properties}
For $p\in A_L$ let $\deg p$ be its largest exponent, with
$\deg0=-\infty$. Write $[v^g]p$ for its coefficient at $g$.
To expand $T_xT_y$ multiply on the left by the letters
of a reduced expression of $x$, starting at $y$ and
reading from the right. At $z$ a letter $s$ can cross
to $sz$ with coefficient one. At a descent it may
instead fold, retaining $z$ with coefficient
$v^{L(s)}-v^{-L(s)}$. A path is a sequence of such
choices. For nonnegative weights a nonzero path
folds only at positive weights. Its fold vector
counts the folds in each simple class, and its
largest exponent is the weight of this vector with
coefficient one. Hence paths of greatest weight
cannot cancel. Chen and Hu
\cite[Theorems~1.3--1.5, (1.2)--(1.3)]{CHbound}
bound the number of folds in finite rank. In particular
the set $\mathcal F_I$ of fold vectors with no fold
on a fixed zero set $I$ is finite. We put
\[
                D_x(L)=\max_{y,z}\deg [T_z](T_x T_y).
\]
The negative triangular
changes of basis preserve a global upper bound. For integral
weights put
\[
 \ba_L(z)=\max_{x,y}\deg h_{x,y,z},\qquad
 \Delta_L(z)=-\deg\tau(C_z),\qquad
 \gamma_{x,y,z^{-1}}=[v^{\ba_L(z)}]h_{x,y,z}.
\]
Thus $\Delta$ may be infinite, and $\ba\ge0$ by $h_{1,z,z}=1$.
At ordered weights we use the same definition of $\ba$
when the maximum exists. An index $d$ is distinguished if
$\ba(d)=\Delta(d)$, and then
$n_d=[v^{-\ba(d)}]\tau(C_d)$.

By the \emph{integral hypothesis} on a zero set we mean that
every nonnegative integral weight with that zero set has the
following properties. We list the exact inputs so that the
statements for general systems are conditional only where
indicated.
\begin{enumerate}
\item[(H1)] One has $\ba\le\Delta$. The value weakly increases
on moving down the two-sided preorder. A comparison at equal
value on any side implies equivalence on that side.
\item[(H2)] The leading product
$t_xt_y=\sum_z\gamma_{x,y,z^{-1}}t_z$ on
$J=\bigoplus_w\Z t_w$ is associative, with $t_w^*=t_{w^{-1}}$.
A nonzero summand requires $x,y,z$ in one two-sided cell,
$z\sim_L y$, $z\sim_R x$ and $x\sim_L y^{-1}$.
\item[(H3)] Each left cell $D$ contains a unique distinguished
element $d$, with $d=d^{-1}$ and $n_d=\pm1$. The idempotent
$f_D=n_dt_d$ selects $D$ by right multiplication and $D^{-1}$
by left multiplication. The trace $\tau_J$ given by $n_d$ on
$t_d$ for distinguished $d$ and zero on other basis elements
satisfies $\tau_J(t_x^*t_y)=\delta_{xy}$.
\item[(H4)] On a level of $\ba$, every coefficient operator
of the left action commutes with every coefficient operator
of the right action. Here the actions are on the quotient
of the span of indices of value at least that level by the
span of those of strictly larger value.
\end{enumerate}
These are the usual consequences of Lusztig's P1--P15
\cite[\S\S14,18]{LusztigBook}. In particular (H3) uses
P2, P3, P5--P7 and P13, with no global unit required.
Under P4, (H4) is equivalent to P15 with independent
parameters \cite[\S14.2]{LusztigBook}, as in
\cite[\S2.3]{SeriesII}. Indeed, if the endpoints have
equal value, P4 forces each contributing intermediate index
to have that value. Taking coefficients in the two parameters
separately gives (H4), and summing gives P15. The
reformulation in \cite[\S14.15]{LusztigBook} assumes
P9 and P10 as well. Compare \cite[\S2]{Giso},
\cite[Proposition~2.3]{ZFinite} and \cite[\S2]{ZAffine}.
For the weaker hypotheses used below, P1 and P4 refer
just to the first two statements of (H1), and P7 to
cyclic symmetry of $\gamma$. Property P2 says that
$\gamma_{x,y,d}\ne0$ for distinguished $d$ requires
$x=y^{-1}$. We use these labels also at
zero or signed weights with the same formulas.
In the numbering of \cite[\S14.2]{LusztigBook}, P9
and P11 require that a comparison at equal value
give equivalence on the left and on both sides,
respectively. P13 requires a unique distinguished
$d$ in each left cell and $\gamma_{x^{-1},x,d}\ne0$
for every $x$ of that cell.

Write $J[e]$ for the span of the indices of value $e$.
Throughout, (T) means that the maxima exist, P1 and P4
hold and the leading coefficients have cyclic symmetry.
For statements about cells we use the integral inputs
of Section~\ref{sub:affinput}. The spherical polynomial
calculations in Sections~\ref{sub:evals},
\ref{sub:evkernel} and~\ref{sub:spharr} are independent of
these inputs.

\subsection{Zero weights}\label{sub:zero}
Suppose $L$ vanishes exactly on $I$ and is positive elsewhere.
Let $G=W_I$,
$\widetilde S=\{gsg^{-1}:g\in G,\ s\in S\setminus I\}$ and
$\widetilde W=\langle\widetilde S\rangle$. By
\cite[Theorem~1.1 and Corollaries~1.3--1.4]{BonDyer},
$(\widetilde W,\widetilde S)$ is a Coxeter system and
$W=\widetilde W\rtimes G$. Its weight at $gsg^{-1}$ is
$L(s)$. In $w=xg$ with $x\in\widetilde W$ and $g\in G$,
$\widetilde\ell(x)$ counts the letters outside $I$ in any
reduced expression of $w$. For its Coxeter matrix see
Gal's formula \cite[Theorem~1.8]{BonDyer}.

Bonnaf\'e \cite[Proposition~2.10 and Corollary~2.13]{BonSemi}
identifies the Hecke algebra with the corresponding crossed
product. For $x,y\in\widetilde W$ and $g,h\in G$ one has
\begin{equation}\label{eq:zero}
 C_{xg}=\widetilde C_x T_g,\qquad
 C_{xg} C_{yh}=\sum_z\widetilde h_{x,gyg^{-1},z} C_{zgh}.
\end{equation}
The left, right and two-sided cells are respectively
$G\widetilde D$, $\widetilde D G$ and $G\widetilde D G$,
taking a cell $\widetilde D$ on the corresponding side.

\subsection{Induction from a standard parabolic}\label{sub:parind}

Let $K\subseteq S$. Write $W^K$ for the shortest
representatives of the cosets $wW_K$, and $\HH_K$ for the
Hecke algebra of $W_K$ over the ambient coefficient ring.
The canonical basis restricts to $\HH_K$. We use Geck's parabolic
induction theorem \cite{GeckInd},
\cite[Proposition~3.2, Corollary~3.5 and
Theorem~3.6]{GeckRelative}. For a left cell $D$ in $W_K$
the induced module $\HH_L\otimes_{\HH_K}V_D^L$ is a
subquotient of the regular module with canonical basis
indexed by $xb$, $x\in W^K$, $b\in D$. In this quotient,
for $\bar C_b$ the class of $C_b$ in $V_D^L$, one has
\begin{equation}\label{eq:induce}
 T_x\otimes\bar C_b
 =\bar C_{xb}+\sum_{\substack{y\in W^K,\ \ell(y)<\ell(x)\\c\in D}}
            a_{yc}\bar C_{yc},\qquad \deg a_{yc}<0 .
\end{equation}

The zero-weight extension is
\cite[\S2.7, (2.8)]{SeriesII}. In particular the
parabolic equivalences lift by induction, the one-sided
partitions restrict by intersection, and the parabolic prefix map
$\pi_K(w)$, with $\pi_K(w)^{-1}w$ shortest modulo $W_K$
on the left, preserves the right preorder. Invert to
obtain the suffix map $\rho_K$ and the left preorder.
For spherical $K$ at positive weights,
$C_{w_K}=\sum_{y\in W_K}v^{L(y)-L(w_K)}T_y$, and
$C_{w_K}\HH_L$ has canonical basis indexed by words
starting with $w_K$ \cite[\S\S8,12]{LusztigBook}.

\subsection{Finite parabolics and affine Weyl groups}\label{sub:affinput}

In finite type we use
\cite[\S15]{LusztigBook}, \cite{EW},
\cite[Propositions~5.1--5.2]{Giso} and
\cite[Theorem~4.1]{TangP} for the positive integral hypothesis.
For rank at most three one can instead use
\cite[Theorem~9.1]{GaoXie}, including the finite
case $B_3$ discussed in \cite[\S25.1.A]{BonBook}.

For finite signed permutations of rank $n$ with
sign weight $b$ and transposition weight $a$ the
positive partition walls are $b=ja$ for $1\le j<n$.
The finite arrangement, including coordinates and
sign images, gives constancy on facets and refinement
from incident chambers \cite[Theorem~4.9]{ZS}.
See also \cite[Table~1 and Corollary~4.4]{ZFinite}
for the finite partitions and integral filtrations.

We also recall the finite character formula. For a positive
integral weight write $s_\chi$ for the Schur element of a
generic simple character $\chi$, normalized by
$\tau=\sum_\chi s_\chi^{-1}\chi$ over a splitting field.
Identify characters by deformation at $v=1$. For any constituent
of a left cell module in our $C$ convention the cell value is
$\tfrac12\deg_v s_\chi$. In the convention obtained by
$T_s\mapsto-T_s^{-1}$ one uses the sign twist, or equivalently
minus half the least exponent. See
\cite[\S\S20.6, 20.10--20.11]{LusztigBook},
\cite[\S4]{TangP} and \cite[\S4.1]{TangAff}.
For $B_n$ use the product of Chlouveraki and Jacon
\cite[Theorem~3.2]{CJ} with $q=v^{2a}$ and parameters
$v^{2b},-1$. In a label consisting of two partitions of
total size $n$, the only mixed factors have degrees determined
by $ah\pm b$, where
\[
 h=\lambda_i-i+\mu'_j-j+1,\qquad (i,j)\in\lambda .
\]
Here $\lambda,\mu$ are the two partitions in either order
and $\mu'_j$ is the height of column $j$. In particular
$1-n\le h\le n-1$, by $i,j\ge1$, $j\le\lambda_i$ and
$\lambda_i+\mu'_j\le n$. Thus both extreme degrees are
linear on those same chambers.

For an irreducible affine Weyl group we take the Coxeter
group itself. Write
\[
           W=\mathcal T\rtimes W_0,\qquad m=|W_0|,
\]
where $\mathcal T$ is the translation lattice and $W_0$
the finite Weyl group. In the Euclidean realization a word
traces a gallery of alcoves, the components cut out by the
reflecting hyperplanes. Starting at the fundamental alcove,
successive prefixes give the successive alcoves. A gallery
is reduced precisely when it crosses no hyperplane twice.
Use a reduced crystallographic root system $\Phi$ such that
$\mathcal T=Q^\vee$ is its coroot lattice. Write $\Phi^+$
for the positive roots, $\alpha_i$ for the simple roots and
$\varpi_i^\vee$ for the dual basis of fundamental coweights.
The hyperplanes are $H_{\alpha,j}=\{x:\alpha(x)=j\}$,
$\alpha\in\Phi^+$, $j\in\Z$. We use the left action on alcoves,
writing $\mathfrak a$ for the fundamental one, on which every
positive root lies between zero and one. Length counts the
hyperplanes separating $\mathfrak a$ and $w\mathfrak a$.
In particular, for translation $t_\lambda$ by $\lambda$
one has $\ell(t_\lambda)=\sum_{\alpha\in\Phi^+}|\alpha(\lambda)|$.
Conjugating a translation by an element of the finite Weyl group preserves this length. See
\cite[\S\S1.11--1.16]{LusztigBook},
\cite[Ch.~4]{Humphreys} and \cite[(1.17)]{Sol}.

For positive integral affine weights we take P1--P15
from Tang's preprint \cite[Theorem~1.1]{TangAff}.
This includes P12, equality of the ambient value on a
standard parabolic with its intrinsic value. For the
unequal cases in affine root rank two see
\cite{GPG,GPC} for the properties and
\cite[Theorems~5.2 and 5.4]{Guilhot} for the partitions.
In particular at positive integral weights in
$\widetilde C_2$ the value of $x$ is the largest
intrinsic value of a factor of $x$ in a finite standard
parabolic. Indeed by \cite[Conjecture~3.3 and
Theorem~5.3]{Guilhot} the two-sided cells are the
connected components of the level sets of this
maximum. Deletion of letters on either side down to
an attaining factor stays on the same level, so P12
gives the formula. Use \cite[Table~1]{Guilhot} for
the dihedral values. The same formula follows at
positive ordered weights by the finite tests below.

We use \cite[\S\S2.4, 2.6]{SeriesXII} for the
zero-weight reduction. On a proper zero set of an
irreducible affine diagram the positive reflection
subgroup has finite rank with finite or affine factors.
The integral hypothesis passes through~\eqref{eq:zero}
since the leading ring is the corresponding crossed
product and the two actions in {\rm(H4)} twist the
inputs by the group components as in~\eqref{eq:zero}.
At the zero weight the algebra is the group ring.
Thus we have the integral hypothesis on every zero
set. By \cite[Theorems~3.1 and 4.7]{SeriesII},
{\rm(H1)--(H4)} and P12 hold also at ordered weights.
For each fixed $x$ its value is determined by a finite
product. There is a unique $z$ with
$[v^0](h_{x^{-1},x,z}\tau(C_z))\ne0$, and
$\ba(x)=\deg h_{x^{-1},x,z}$. Thus only finitely many
signs of integral forms are needed for any fixed list
of indices, by triangular recursion.

For the proof of Proposition~\ref{prop:opprow}
and the additional comparison~\eqref{eq:secondcut}
we use a further consequence of Tang's proof in
$\widetilde C_n$. At each positive integral weight and
each degree $e$, the complex leading algebra on that
level is generated as a two-sided ideal by the units
of the degree-$e$ finite parabolic cell rings.
Indeed \cite[Theorem~6.1]{TangAff} gives the finite
parabolic attainment assumed in \cite[Proposition~4.3]{TangAff}.
By \cite[Lemmas~3.5, 4.2 and Proposition~4.5, in particular
(4.7)]{TangAff}, the Fourier product there is the
original leading product and the units have the
indicated finite supports. In particular every
two-sided cell meets a finite standard parabolic,
since projection onto its summand cannot kill all
these units. We use this separate input only in the
two comparisons specified above.

For the count in Section~\ref{sub:endsplit} we use
\cite[Theorem~4.6]{GuilCount}. In an irreducible
affine Weyl group with positive integral weights
the lowest two-sided cell contains exactly $|W_0|$
left cells, and hence as many right cells. We use
the result also for positive ordered weights. Indeed
realize the same comparisons of spherical longest
weights at integral weights. The minimal prefixes in
Theorem~5.7 of~\cite{SeriesII} depend only on the maximizing
subsets.

\subsection{Finite signed permutations and degrees}\label{sub:schurXIII}

We use the following explicit version of the Schur
formula for the bipartition $(\lambda,\mu)$ of size
$n$, with the first component corresponding to
$v^{2b}$. Write $n(\nu)=
\sum_j(j-1)\nu_j$ and sort the combined rows as $\nu$.
With $h_{ij}^{\lambda,\mu}=\lambda_i-i+\mu'_j-j+1$
and $x_+=\max(x,0)$, its value is
\begin{align}
 -a n(\nu)&+a\sum_{\rho=\lambda,\mu}
               \sum_{(i,j)\in\rho}(h_{ij}^{\rho,\rho}-1)
       +\sum_{(i,j)\in\lambda}(a h_{ij}^{\lambda,\mu}+b)_+
       \notag\\[-2pt]
      &\hspace{30mm}
       +\sum_{(i,j)\in\mu}(a h_{ij}^{\mu,\lambda}-b)_+ .
       \label{eq:schur}
\end{align}
The two diagonal sums count both components even if equal.
This is half the highest degree in \cite[Theorem~3.2]{CJ}
with the parameters of Section~\ref{sub:affinput}.

For positive real weights put $t=b/a$. Divide~\eqref{eq:schur}
by $a$ and denote the result by $F_{\lambda,\mu}(t)$.
Write $c_j=\binom j2$ and put
$g(\lambda)=2n(\lambda')-n(\lambda)$. In the asymptotic
range $t>n-1$ we have
\begin{equation}\label{eq:asymB}
       F_{\lambda,\mu}(t)=|\lambda|t+g(\lambda)+n(\mu'),
       \qquad n(\mu')=\sum_i c_{\mu_i}.
\end{equation}
This is the formula of Geck and Iancu
\cite[Example~3.6]{GIa} after the change of label
to $(\mu',\lambda')$. It follows also from~\eqref{eq:schur}.
Indeed $n(\nu)-n(\lambda)-n(\mu)$ counts
$\sum_j\lambda'_j\mu'_j$. This cancels the mixed term
in the sum of the $\lambda$-hooks. The expression
in~\eqref{eq:asymB} therefore holds whenever all the
$\lambda$-terms and none of the $\mu$-terms in the two
positive-part sums are active.

\subsection{Two sign calculations and the affine support filtration}
\label{sub:supportinput}

Fix the following conventions.
Number the generators of type $B_m$ by $0,\ldots,m-1$,
starting with the sign change. Let $b$ be its weight
and let $a$ be the common weight of the adjacent
transpositions. Set
\[
  g_0=1,\qquad
  g_j=g_{j-1}(s_{j-1}\cdots s_1s_0).
\]
Thus $g_j$ reverses the first $j$ coordinates and
changes their signs. Put $\sigma_{[j,m]}$ equal to the
longest permutation on positions $j,\ldots,m$.
We use two results of Bonnaf\'e for positive weights,
with numbering in the cited arXiv versions.
\begin{enumerate}
\item For $b>(j-1)a$ one has
\begin{equation}\label{eq:BonPi}
 C_{g_j}=T_{\sigma_{[1,j]}}^{-1}
             \prod_{i=1}^j (T_{\tau_i}+v^{-b}),
\end{equation}
where $\tau_i$ changes the sign in position $i$.
Apply \cite[Propositions~2.5 and 5.1]{BonnafeAsym}
in rank $j$. For $b>(m-1)a$ the number of negative
entries is constant on each two-sided cell
\cite[Corollary~5.2]{BonnafeAsym}, \cite{BI}.
Also in this range the $C_{g_m\sigma}$ for permutations
$\sigma$ span a two-sided ideal. Indeed these are
exactly the indices with $m$ negative entries, and
\cite[Propositions~2.1(c) and 5.1]{BonnafeAsym}
give the ideal first for the lexicographic order with
$b$ dominant and then by specialization.
\item If $b\le(m-1)a$, then for every $1\le j\le m$,
\begin{equation}\label{eq:Bonedge}
   v_j=\sigma_{[j,m]}g_j\ \sim_R\ v_j s_0 .
\end{equation}
This is \cite[Proposition~6.1 and Remark~6.2]{BonnafeCells}
after inversion, using the reduced expression for
$u_{j,m}$ in that proof. It is one of the elementary
relations, independent of the assertion on generation
by such relations corrected in \cite{BonnafeErratum}.
The two elements have $j$ and $j-1$ negative entries.
\end{enumerate}
For finite signed permutations use the length and
sign-change formulas of \cite[\S8.1]{BjBr}.

In particular the sign count is the number of
occurrences of $s_0$. The shortest signed permutation
with all $m$ entries negative is $g_m$ of length
$m(m+1)/2$. Indeed the sign changes and all pairs
with negative sum contribute $m+\binom m2$ to the
length. The remaining term counts inversions and
vanishes on $g_m$.

In type $\widetilde C_n$, $n\ge2$, use parameters
$(b,a,c)$ in the order $s_0$, $s_1,\ldots,s_{n-1}$,
$s_n$. Thus our $b,c$ are interchanged relative to
\cite{ZAffine}. The fundamental alcove is
$1/2>x_1>\cdots>x_n>0$. The generators act by
$x_1\mapsto1-x_1$, the adjacent transpositions,
and $x_n\mapsto-x_n$, respectively.
Write $w=t_\eta \sigma$ with $\eta\in\Z^n$ and
$\sigma$ a signed permutation. Put
\[
 r(w)=|\{i:\eta_i\ne0\}|,\qquad
 \epsilon(w)=(\operatorname{sgn}\eta_i)_{i=1}^n.
\]
We call $r(w)$ the support size. If $r(w)=r$,
the remaining signed permutation $y(w)$ has rank
$n-r$. Retain the rows of $\sigma$ where $\eta_i=0$
and their nonzero columns, in their original orders.
This gives the finite entry in \cite[(5.4)]{ZAffine}
by the shortest representatives there.
We use the following results in the undaggered
convention. The automorphism $T_s\mapsto-T_s^{-1}$
applied to the canonical basis leaves the structure
constants unchanged.
\begin{enumerate}
\item Put $j_r=2n-\max(1,r)-1$ for $0\le r\le n$.
If $a,b,c\ge0$ and $b>c+j_r a$, the indices of
support size at least $r$ are two-sided lower.
Every cell through size $r$ has that size throughout.
For a right cell both $\epsilon(w)$ and the finite
right cell of $y(w)$ are constant. For a left cell
invert the elements. For a two-sided cell the finite
two-sided cell of $y(w)$ is constant
\cite[Lemma~5.6, Theorem~5.7 and Corollary~5.8]{ZAffine}.
The rank-zero finite group is trivial.
\item At a weight $X=(B,0,C)$ with $B>C\ge0$,
these data classify the cells on each side, using
the residual finite weight with end $C$ and middle
zero \cite[Theorems~7.2 and 7.4]{ZAffine}. More
generally at middle zero the two end reflections
and their conjugates under the permutation subgroup
give $n$ commuting infinite dihedral factors, one
per coordinate. The group is their semidirect product
by the symmetric group. Use \cite[Corollary~2.13
and Proposition~5.2]{BonSemi} for the cell rule.
At $B=C>0$ each coordinate has three right labels,
the identity and the two possible initial letters
of a nonempty dihedral word. These correspond to the
three regions $0<x_i<1/2$, $x_i>1/2$, $x_i<0$
of the image alcove. Indeed the two possible initial
reflections send the alternating intervals to the
two sides of the fundamental interval. The two-sided
label is the number of nonidentity coordinates,
and the left labels use $w^{-1}$.
\item For $B>C\ge0$ and positive integral $(b,a,c)$,
if $b>c+j_r a$ and also $c>(n-r-1)a$ when $C>0$,
the integral modules of the size-$r$ cells at $X$
admit filtrations by the corresponding modules at
$(b,a,c)$ after augmentation
\cite[Theorem~7.7]{ZAffine}. This is the sufficient
module comparison used in Section~\ref{sec:middle}.
\end{enumerate}

\subsection{Spherical functions and characters}\label{sub:satakeinput}

We give the normalizations for Section~\ref{sec:spherical}.
Keep the coordinates of Section~\ref{sub:supportinput}
for $\widetilde C_n$, and take $a,b,c>0$. Put
$K=\{s_0,\ldots,s_{n-1}\}$, $w=w_K$, $N=L(w)$.
To use the finite group $W_K$ at the origin change
coordinates to $r_i=1/2-x_{n+1-i}$. The fundamental
alcove has the same inequalities in the $r_i$.
Translations $t_\lambda$ in this subsection are
in the $r$ coordinates. The sign change of the
finite Weyl group now has weight $b$, the affine
reflection has weight $c$. Write $B_m$ for the group
of signed permutations on $m$ letters, acting on
the variables $z_i$ by permutations and inversions.
Put
\[
 \mathcal A_m=A_L[z_1^{\pm1},\ldots,z_m^{\pm1}]^{B_m},
 \qquad \mathcal A_0=A_L .
\]
Indices $\lambda=(\lambda_1\ge\cdots\ge\lambda_n\ge0)$
are integral. Write $\ell_0(\lambda)$ for the number
of positive parts. The dominant translations $t_\lambda$ represent
the $W_K$ double cosets. In $W_K t_\lambda W_K$ the
unique longest element is $d_\lambda=w\cdot t_\lambda$.
Indeed $w$ acts by $-1$ in the $r$ coordinates,
so $d_\lambda$ is an involution. The separating
hyperplanes of $w t_\lambda$ give the length
$n^2+2\sum_i(n+1-i)\lambda_i$ by counting
$2r_i$ and $r_i\pm r_j$ for $i<j$. Thus it has
all the required descents on both sides.
Use
\[
 S_\lambda=\sum_{x\in W_K t_\lambda W_K}
                      v^{L(x)-L(d_\lambda)}T_x,\qquad
 H_K=\sum_{u\in W_K} v^{2L(u)-N}.
\]
The spherical algebra $\mathcal S_K$ is
$C_w\HH_L\cap\HH_L C_w$ with multiplication
$f\star g=fg/H_K$ and identity $C_w$.
It has the bases $S_\lambda$ and $C_{d_\lambda}$.
The latter assertion follows also from
Section~\ref{sub:parind}. The Satake isomorphism is
\begin{equation}\label{eq:satake}
 \Psi:\mathcal A_n\longrightarrow\mathcal S_K,\qquad
       f\longmapsto f(\theta) C_w
\end{equation}
using the Bernstein monomials at this origin.
For dominant $\lambda,\mu$ the monomial
$z^{\lambda-\mu}$ maps before multiplication by $C_w$
to $\theta_{\lambda-\mu}=T_{t_\lambda}T_{t_\mu}^{-1}$.
The map intertwines bar, with bar on $\mathcal A_n$
acting on coefficients. See \cite[\S\S3--5, proof of
Theorem~6.2]{Knop}, in particular (5.2)--(5.3),
where the simple parameters are $v^{-L(s)}$ in
our notation. The elements $\Psi^{-1}(S_\lambda)$
are monic triangular on orbit sums in dominance
order, so in particular in the displayed length
order. Here a smaller dominant weight has weakly
smaller initial partial sums, with some strict
inequality. Indeed apply \cite[Theorem~5.1]{Knop} to
independent positive parameters ordered with $b>c$.
The resulting triangular identities are over the
Laurent ring in three independent variables.
Since $\Psi$ and the $S_\lambda$ are defined there
without an order, the identities hold under all
parameter evaluations. Unitriangular inversion is
finite on every initial length interval.

For clarity we record the Macdonald formula in
this normalization. Set $q=v^{-2a}$, $u=v^{-b-c}$,
$t=v^{c-b}$, and set
$Q_\lambda=\sum_{\pi\in B_n,\ \pi\lambda=\lambda}
 v^{-2L(\pi)}$ using the identification $B_n=W_K$.
Then
\begin{align}
 \Psi^{-1}(S_\lambda)
  &=Q_\lambda^{-1}\sum_{\pi\in B_n}\pi
          \big(z^\lambda\,\mathfrak c(z)\big),
                                       \label{eq:park}\\
 \mathfrak c(z)
  &=\prod_{i<j}
   \frac{(1-q z_j/z_i)(1-q/(z_i z_j))}
        {(1-z_j/z_i)(1-1/(z_i z_j))}
    \prod_i\frac{(1-u/z_i)(1+t/z_i)}{1-z_i^{-2}} .
                                       \label{eq:parkc}
\end{align}
This is \cite[(6.4)--(6.7), Theorem~6.9]{Park},
including the nonreduced case. To see the scalar,
$C_w T_{t_\lambda} C_w$ is spherical and supported
in the one double coset. Applying the character
$T_x\mapsto v^{L(x)}$ gives
$C_w T_{t_\lambda} C_w=v^N Q_\lambda S_\lambda$.
Indeed, with $Q_0$ the sum over $B_n$, the character
on $S_\lambda$ is
$v^{L(d_\lambda)}Q_0^2/Q_\lambda$ by the
length-additive double coset decomposition. The
averaging idempotent in \cite[(6.3)]{Park} is
$C_w/(v^N Q_0)$ and his $x^\lambda$ is
$T_{t_\lambda}$ for dominant $\lambda$. The factor
at the sign change in \cite[(6.6)]{Park} has
$q_n=v^{2b}$ and $q_0=v^{2c}$. These substitutions
give~\eqref{eq:park}--\eqref{eq:parkc}. In
particular the finite Poincar\'e sum in his
denominator is $v^{2N}Q_0$ and the root product
in his numerator is $v^{2N}\mathfrak c(z)$.
These are Laurent identities after clearing
denominators. As $Q_\lambda$ has constant term
one and all other terms have negative degree,
they hold also at positive ordered weights.

We use the Weyl character formula
\cite[Lectures~24--25]{FH}. Write $\chi^C_\mu$
for the irreducible character of $\mathrm{Sp}_{2m}$
with highest weight $\mu$, and $\chi^B_\mu$ for that
of $\mathrm{SO}_{2m+1}$, with integral dominant
weights of length at most $m$. These are complex
groups and we use their ordinary character rings.
In~\eqref{eq:parkc} in $m$ variables put $q=u=0$
and $t=0$ or $1$. The signed orbit sum as in
\eqref{eq:park}, without the normalizing denominator,
gives respectively $\chi^C_\mu$ or $\chi^B_\mu$.
Indeed $1+z_i^{-1}$ cancels in the latter denominator.
For the type $C$ sum a last exponent $-1$ gives zero
by singularity of the shifted weight. Each character
family is a $\Z$-basis of the integral invariant
ring. The coefficient of the trivial character in
the product of two irreducibles is their Kronecker
delta, since the longest element is $-1$. In rank
zero both rings are $\Z$ with one character.

For $Y_i=z_i+z_i^{-1}$, the single-column characters
are given by
\[
  \chi^C_{(1^j)}(Y)
    =[u^j](1-u^2)\prod_{i=1}^m(1+Y_i u+u^2),
                      \qquad 0\le j\le m .
\]
This is \cite[Definition~2.1 and Corollary~8.8]{HoshinoShiraishi}
with the generating variable there set to $-u$.

For a list $Y=(Y_1,\ldots,Y_m)$ of variables, write
$e_i(Y)$ and $h_i(Y)$ for the elementary and complete
symmetric polynomials, with $e_0(Y)=h_0(Y)=1$. Thus
$\sum_{i\ge0} h_i(Y)u^i=\prod_j(1-Y_ju)^{-1}$,
the reciprocal of $\sum_{i\ge0}(-1)^i e_i(Y)u^i$.
The Schur polynomial $s_\mu(Y)$ is the ratio of
$\det(Y_i^{\mu_j+m-j})$ to $\det(Y_i^{m-j})$.
These polynomials form an integral basis of the symmetric
polynomials. The Pieri rule for $s_\mu e_i$ sums the
$s_\nu$ obtained by adding $i$ boxes to the diagram of
$\mu$ with at most one box in each row
\cite[Ch.~I, \S\S2, 3, 5]{MacHall}. Only diagrams
with at most $m$ rows contribute.

\subsection{Maximal levels, ordered facets and refinement}\label{sub:priorXIII}

\smallskip
\noindent\emph{Facets and refinement.}
A finite arrangement consists of hyperplanes given by
nonzero integral linear forms on the simple classes.
It is complete if it includes the coordinate hyperplanes.
A facet is specified by the signs of the defining forms,
and a chamber is a facet with no vanishing signs.
We say that the facet of $Y$ is incident to $X$ if
all signs nonzero at $X$ are unchanged at $Y$.
Signs of any finite set of integral forms at an ordered
weight are realized at an integral weight
\cite[Lemma~2.1]{SeriesII}. Write $Y\rightsquigarrow X$
for a weak specialization, namely a surjective group
homomorphism $\psi:\Gamma_Y\to\Gamma_X$ preserving
nonnegativity and satisfying $\psi\circ Y=X$ on $\Lambda$.
For example a lexicographic refinement $(X,\eta)$
projects to $X$. One may take the additional weight
$\eta$ injective on the lattice of simple classes.

For a union $E$ of $X$-cells on a given side,
refinement on $E$ means that each $Y$-cell on that
side meeting $E$ lies in a single $X$-cell in $E$.
This holds under weak specialization assuming the
integral hypothesis on the two zero sets
\cite[Theorem~4.3]{SeriesIII}. For integral filtrations
with the specialized cell modules as sections see
\cite[Theorem~3.3]{SeriesIV}. In affine type a finite
complete arrangement gives constancy of the partitions
on facets and refinement under incidence
\cite[Theorems~5.1 and 5.13]{SeriesXII}. The alternative
construction in the latter proof uses a finite list
obtained from elements of length at most
$|W_0|^2-1$, independently of finite parabolic
generation. At a positive weight $X$ the generation
formula on a given side means that the $X$-equivalence
is generated by the equivalences of all incident
chambers on that side \cite[Conjecture~A]{BonSemi}.
We also use the formula on a union of $X$-cells by
restricting all these relations. Two-sided equivalence
is the join of left and right equivalence under
{\rm(H1)}, since the value stays constant on any
closed path of comparisons.

\smallskip
\noindent\emph{The largest value and its rows.}
Write $\mathcal M(X)$ for the spherical subsets
maximizing $X(w_P)$ and put
\[
            M(X)=\max_P X(w_P)
                =\max_{\lambda\in\mathcal F_I}X(\lambda)
\]
for a nonnegative weight with zero set $I$. By
\cite[Proposition~5.1]{SeriesII} this is the largest
degree of any standard or canonical product.
The two tables at this degree agree. Modulo the
zero coordinates the convex hull of the maximizing
fold vectors is the convex hull of the simple class
counts of the maximizing longest elements.
Let $V_X$ be the lowest two-sided cell, meaning the
one below every element in the two-sided preorder.
It is the level of value $M(X)$ and consists of all
elements with a reduced factor
$d_P=w_Pw_{P\cap I}$, $P\in\mathcal M(X)$
\cite[Theorems~5.7, 5.14 and 5.16]{SeriesII}.
For the affine description see also
\cite[Theorem~5.4]{BGasym}.

For any $y$ put $\mathcal C(y)=\{q:yq=y\cdot q\}$.
Each $x\in V_X$ has a unique prefix $y$ minimal in
$V_X$. Such a $y$ has the form $p\cdot d_P$, and
its right cell is $R_y^X=\{yq:q\in\mathcal C(d_P)\}$,
where $\mathcal C(y)=\mathcal C(d_P)$.
At positive $X$, let $w=w_P$ be maximizing.
For $p,q^{-1}\in W^P$, $pwq=p\cdot w\cdot q$.
If $pw$ is a minimal prefix then the map
$C_{wq}\mapsto C_{pwq}$ identifies the induced right
ideal $C_w\HH_X$ with the based right ideal on its
row \cite[(5.3) and Theorem~5.7]{SeriesII}.
For $X,Y>0$ and
\[
 \max_{\lambda\in\mathcal F_\varnothing,\ X(\lambda)<M(X)}
        Y(\lambda)<\min_{P\in\mathcal M(X)}Y(w_P)
\]
the set $V_X$ is two-sided lower at $Y$ and refinement
holds there. For minimal $pw$ as above the operator
of left multiplication by $T_{pw}$ at $Y$ has degree
at most $Y(w)$ in canonical coordinates, with matrix
at that degree sending $wq$ to $pwq$ and killing
the other indices. Also $pwq\sim_L^Y wq$, and the
entire row $R_{pw}^X$ is a single right $Y$-cell
if $w$ still maximizes. See \cite[Theorem~5.21 and
Corollary~5.22]{SeriesII}. This strict inequality
holds in particular for every lexicographic
refinement of $X$.

\smallskip
\noindent\emph{Opposite perturbations on one level.}
Here we recall \cite[Theorems~4.4--4.5]{SeriesII}
and \cite[\S6.1, especially (6.2)--(6.4) and
Lemma~6.2]{SeriesIII}. For a positive $L$ and
a second weight $\eta$ use $Y=(L,\eta)$ and
$Z=(L,-\eta)$ in lexicographic order. Identify
their lattices by retaining the exponents of $Y$
and reversing the order on the kernel of the primary
projection $\chi$ for $Z$. Put $B_\chi=\Z[\ker\chi]$
and let $P_e$ retain precisely the terms of primary
degree $e$. Under {\rm(T)} at these weights, the two
$B_\chi$-spans of the canonical basis elements with
$\ba_L(x)\ge e$ agree, and likewise with $>e$.
The quotient has two unitriangularly related bases
$c_x^Y,c_x^Z$ indexed by $\ba_L(x)=e$. For a lift
$\xi$ of $e$ the product on this quotient is
\[
               u\circ v'=v^{-\xi}P_e(uv').
\]
One uses ordinary multiplication before projection.
The product and the anti-involution specialize at
$B_\chi\to\Z$ to the operations on $J_L[e]$.
In particular an output with value $\xi$ in both
orders has coefficient of largest secondary exponent
at most zero in the $Y$-basis and smallest at least
zero in the $Z$-basis, always measuring exponents
in the $Y$-order. At exponent zero these coefficients
are the respective leading products.

On any subset of the level with equal $B_\chi$-spans
in the two bases, the cited lemma supplies a common
unitriangular basis. Its lower corrections have
strictly negative secondary exponents in the
$Y$-basis and strictly positive ones in the $Z$-basis.
It is orthonormal for the form
$g(u,u')=\sigma(u^*\circ u')$ with
$\sigma(u)=v^\xi P_{-e}\tau(u)$ computed on a lift
to the weak cut. If under augmentation the common
span becomes the coordinate span of that subset,
this basis specializes to the corresponding $t_x$.

\section{Two parameter walls in affine type C}
\label{sec:middle}

Take $\widetilde C_n$ with $n\ge2$. Use the notation
and the inputs of Section~\ref{sub:supportinput},
in particular $L=(b,a,c)$ with $b$ at node zero.
We compare with $X=(B,0,C)$ where $B\ge C\ge0$.
Diagram reversal covers the other ordering of the
ends. The two weights need not be related by an
order-preserving map.

\subsection{Detecting a support cut by one simple step}
\label{sub:affstep}

Write $U_r=\{w:r(w)\ge r\}$ and $D_r=\{w:r(w)=r\}$.
For $1\le r\le n$ set
\[
 \rho_r=s_r\cdots s_{n-1}s_n s_{n-1}\cdots s_r,\qquad
 h_r=w_{\{s_r,\ldots,s_n\}},\qquad h_{n+1}=1 .
\]
Thus $\rho_n=s_n$ and $h_r=\rho_r\cdot h_{r+1}
=h_{r+1}\cdot\rho_r$. Put
\[
 x_r=g_{r-1}h_r,\qquad
 z_r=h_r g_r=x_r(s_{r-1}\cdots s_1s_0),\qquad
 M_r=L(\rho_r)+(r-1)a=c+(2n-r-1)a .
\]
The products defining $x_r,z_r$ add lengths by disjoint
supports. The action of $g_j$ here reverses the first
$j$ coordinates and reflects them about $1/2$.
Consequently $z_r\in D_r$ and $x_r,z_r s_0\in D_{r-1}$.

The finite counterpart of the step below is
\eqref{eq:Bonedge}. In affine type
\cite[Theorem~5.7]{ZAffine} characterizes the
two-sided lower set property of $U_r$ at positive
weights and gives a crossing at $b=M_r$.
We determine when a cell can cross, on both sides
of that hyperplane, by keeping the entire final
reflection $\rho_r$ in the multiplier.

\begin{lemma}[A coefficient across the cut]\label{lem:supportedge}
Let $a,b,c>0$. If $(r-1)a<b\le M_r$, then
\begin{equation}\label{eq:edgecoeff}
 \deg [C_{x_r}] C_{z_r}T_{\rho_r}=M_r-b,\qquad
 [v^{M_r-b}][C_{x_r}] C_{z_r}T_{\rho_r}=(-1)^{r-1}.
\end{equation}
In particular $x_r\sim_R^L z_r$ throughout this range.
\end{lemma}
\begin{proof}
First apply~\eqref{eq:BonPi} in rank $r$.
We recall the part of its expansion used in the
proof of \cite[Lemma~5.3]{ZAffine}. Write
$\sigma=\sigma_{[1,r]}$. For $J\subseteq[1,r]$
let $\tau_J$ change the signs in $J$ in the finite
signed permutation model, and put
$\tau_J=\alpha_J\cdot g_J$ with $\alpha_J\in S_r$
and $g_J$ shortest on the left for $S_r$.
Here $g_{[1,r]}=g_r$. Sorting gives
$\ell(\alpha_J)=\sum_{i\in J}(i-1)$. The sign
changes have additive lengths, so the summand in
\eqref{eq:BonPi} for $J$ is
\[
    v^{-(r-|J|)b}T_{\alpha_J^{-1}\sigma}^{-1} T_{g_J},
       \qquad
       \ell(\alpha_J^{-1}\sigma)=\sum_{i\notin J}(i-1).
\]
Every term in the inverse on the permutation factor
multiplies $T_{g_J}$ with addition of lengths.
Each inverse letter is $T_i-(v^a-v^{-a})$.
In expanding a product of these inverse letters the
degree costs at most $a$ per step. Indeed at a descent
the two terms on the old index cancel and at an ascent
there is only the crossing and the scalar correction.

The full set $J$ gives $T_{g_r}$. All other coordinates
of $C_{g_r}$ have degree at most
$-b+(r-1)a<0$. At that degree the entire vector is
$(-1)^{r-1}T_{g_{r-1}}$, since one must omit exactly
the index $r$ and take the highest scalar correction
at each of the $r-1$ inverse letters.

Since the two supports are disjoint,
$C_{z_r}=C_{h_r} C_{g_r}$ by triangularity.
The terms with $T_{g_r}$ in this expansion multiply
$T_{\rho_r}$ with addition of lengths. Indeed
$h_r g_r\rho_r=\rho_r g_r h_{r+1}\rho_r$
is reduced by the normal form in
\cite[(5.4) and Lemma~5.3]{ZAffine}. Every element
of the tail parabolic is a suffix of $h_r$.
All other terms can gain at most $L(\rho_r)$
in degree. Thus the whole vector has degree at
most $M_r-b$. At $T_{x_r}$ the indicated special
coordinate of $C_{g_r}$ contributes its top term
times $v^{L(\rho_r)}$, because $g_{r-1}$ commutes
with the tail and
$C_{h_r} T_{\rho_r}=v^{L(\rho_r)} C_{h_r}$.
No other term can contribute at this degree.
In particular the terms using $g_r$ have support
size $r$ after multiplying by $\rho_r$, so cannot
give $x_r$ even when $M_r=b$. The off-diagonal
change to canonical coordinates has strictly negative
degrees. This proves~\eqref{eq:edgecoeff}.
The resulting comparison and the reduced prefix
$x_r$ give the equivalence.
\end{proof}

\begin{theorem}[Support and cell equivalence]\label{th:supportedge}
For every nonnegative ordered $L=(b,a,c)$ and every
$1\le r\le n$, the following are equivalent.
\begin{enumerate}
\item $b>M_r$.
\item $U_r$ is two-sided lower.
\item $U_r$ is a union of cells.
\item $D_r$ is a union of cells.
\item $z_r$ and $z_r s_0$ lie in different right cells.
\end{enumerate}
In (3) and (4) one may use any one of the three
partitions. In (5) one may instead use two-sided
cells, or use the two inverse elements and left cells.
For $r=0$, $D_0$ is a union of cells on any of the
three sides exactly when $b>M_1$.
\end{theorem}
\begin{proof}
The sufficient implications follow from
Section~\ref{sub:supportinput}. Suppose $b\le M_r$
and first take strictly positive weights.
If $b>(r-1)a$, Lemma~\ref{lem:supportedge} gives
\[
          x_r\sim_R^L z_r\le_R^L z_r s_0\le_R^L x_r .
\]
Otherwise apply~\eqref{eq:Bonedge} with $m=j=r$.
The resulting relation $g_r\sim_R^L g_r s_0$
lifts after left multiplication by $h_r$.
Indeed $C_{h_r} C_u=C_{h_r u}$ for every $u$ in
the parabolic on $0,\ldots,r-1$, by disjoint
supports. Thus all the right steps in that parabolic
lift with their coefficients. In both cases we have
one right cell meeting both sizes $r-1,r$.
Inversion preserves support size, giving the left
obstruction as well. In particular in the failure
range each prescribed pair also remains together
two-sidedly.

For zero weights follow $L$ lexicographically by
the constant weight one. The resulting positive
weight still satisfies $b\le M_r$ in its own
group. Apply the positive result and
Theorem~4.3 of~\cite{SeriesIII} using the affine inputs of
Section~\ref{sub:affinput}. Finally use $r=1$
for the claim at size zero. It also follows directly
from Theorem~6.8 of~\cite{SeriesXII} for the finite
parabolic on $1,\ldots,n$.
\end{proof}

\begin{example}\label{ex:edgeC}
For $\widetilde C_3$ with $a=3,c=4$ the step at size
$r$ has threshold $M_r=19-3r$ and leading coefficient
$(-1)^{r-1}$ in~\eqref{eq:edgecoeff} for
$3(r-1)<b\le M_r$. Writing generators as digits gives
$(z_1,z_2,z_3)=(1232123230,2323010,3010210)$.
For instance at $b=12$ the first two steps stay
within right cells, while the third crosses between
two distinct two-sided cells.
\end{example}

\subsection{Exact refinement for each part of the middle wall}
\label{sub:middlerefine}

In finite type $B_m$, give the middle generators
weight $a$ and the end weight $c$. At middle weight
zero and positive end weight, the right partition
records which output coordinates carry negative
signs, the left partition uses the inverse, and the
two-sided partition records the number of negative
entries. This is the zero-weight decomposition
$(A_1)^m\rtimes S_m$. The finite partitions at
$(a,c)$ refine these partitions for $c>(m-1)a$
by the asymptotic chamber in Section~\ref{sub:affinput}
and finite-type refinement. At $a=0,c>0$ they
coincide. For $a,c>0$ with $c\le(m-1)a$,
\eqref{eq:Bonedge} and inversion give a failure
at \emph{each} prescribed number of negative entries.
For the number zero take $j=1$ there. At $c=0$
the same failure follows by a zero-weight sign change.
These statements include rank one directly.

\begin{theorem}[Middle-wall refinement]\label{th:middle}
Let $X=(B,0,C)$ with $B\ge C\ge0$, $B>0$, and
$L=(b,a,c)\ge0$ be arbitrary ordered weights.
For each assertion the criterion is the same
for any one of the three partitions.
\begin{enumerate}
\item Suppose $B>C$. Refinement on $D_r$,
$0\le r\le n$, holds exactly when
\begin{equation}\label{eq:middlesharp}
 b>c+j_r a,\qquad
 c>(n-r-1)a\quad\text{if } C>0\text{ and }r<n .
\end{equation}
Here $j_r=2n-\max(1,r)-1$. The same criterion
holds for refinement on all indices of support
size at least $r$. In particular the full partition
requires exactly
\[
        b>c+2(n-1)a,\qquad
        c>(n-1)a\quad\text{if } C>0.
\]
On the lowest two-sided cell the sole condition
is $b>c+(n-1)a$.
\item Suppose $B=C$. On the set of elements with
exactly $k$ nonidentity coordinates in the dihedral
decomposition, for any $0\le k\le n$, the criterion is
\begin{equation}\label{eq:tiedsharp}
                        \min(b,c)>(n-1)a .
\end{equation}
Thus the same inequality is necessary and sufficient
on the whole group and on the lowest cell.
\end{enumerate}
\end{theorem}
\begin{proof}
For (1) the first inequality is necessary by
Theorem~\ref{th:supportedge}, since $D_r$ is a union
of $X$-cells. Suppose $C>0$ and $r<n$.
For $u$ in the finite parabolic on $r+1,\ldots,n$
use the element $g_r u$ of size $r$. Its residual
entry is $u$. The two parabolics on $0,\ldots,r-1$
and $r+1,\ldots,n$ commute. Consequently every
cell equivalence in the second parabolic lifts
with $g_r$ fixed, by multiplication of canonical
bases in the direct product. The finite sign
comparison above in rank $n-r$ forces the other
inequality. Conversely the first inequality gives
support size, the signed supports on the relevant
sides and the corresponding finite cell of the residual
entry by Section~\ref{sub:supportinput}. The second
gives refinement for the finite entries. If $C=0$
these entries have just one cell at $X$.
This proves sufficiency by the same section.
The conditions weaken as $r$ increases, proving
the assertion on the union of sizes as well.
At $X$ a maximizing finite parabolic is the one
on $0,\ldots,n-1$, whose shortest representative
$g_n$ has full support. The full-support set is
one two-sided cell by the residual description,
so is $V_X$ by Theorem~5.14 of~\cite{SeriesII}.

For (2) consider the parabolic prefixes in the two
rank-$n$ finite parabolics obtained by deleting one
end. In the parabolic on $0,\ldots,n-1$ the output
signs of the prefix record precisely the coordinates
of $w\mathfrak a$ above $1/2$. Indeed its finite
reflections act by signed permutations about the
common centre $(1/2,\ldots,1/2)$. The shortest
left-coset remainder is in the fundamental sector
for those reflections, by its absence of left descents.
All its coordinates are below $1/2$. Similarly the
other prefix records the coordinates below zero,
by using signed permutations about the origin.
Under~\eqref{eq:tiedsharp} both sets are fixed on
each right $L$-cell by the finite sign comparison
and Section~\ref{sub:parind}. Together these are
exactly the three labels of Section~\ref{sub:supportinput}.

Invert for the left assertion. At the parameters in
question every two-sided cell is generated by its
left and right relations. In fact in a two-sided
path returning to its start the value is constant
by (H1), so every step is a one-sided equivalence.
This applies directly at ordered weights by
Theorem~3.1 of~\cite{SeriesII} on the given zero set. This proves
the two-sided assertion.

For necessity restrict to either rank-$n$ parabolic.
The number of nonidentity dihedral coordinates
there is precisely the number of negative entries
in its signed permutation model. If the corresponding
end weight is at most $(n-1)a$, the finite step above
gives an $L$-cell meeting the prescribed number $k$
and a different number. This equivalence persists
in the ambient group. Finally the largest level
at $X$ is the orbit with all coordinates nonidentity,
by the equal-end dihedral rule.
\end{proof}

\begin{corollary}\label{cor:modulecut}
In case {\rm(1)} of Theorem~\ref{th:middle}, let
$L$ have positive integral weights. On size $r$,
condition~\eqref{eq:middlesharp} is necessary and
sufficient for the joint assertion of refinement
and integral filtrations after augmentation, using
each corresponding $L$-cell once. Below these bounds
refinement already fails on the specified size.
\end{corollary}
\begin{proof}
For sufficiency apply \cite[Theorem~7.7]{ZAffine}
with the end variables interchanged. The condition
there at residual rank zero is automatic. Necessity
is Theorem~\ref{th:middle}.
\end{proof}

\begin{example}\label{ex:middlegap}
For $n=3$, $X=(5,0,3)$ and $L=(9,1,6)$, refinement
holds on size three and fails on size two, since
$9>6+2$ but $9=6+3$. Changing the wall weight
to $(5,0,5)$ gives refinement on all sizes measured
by the number of nonidentity dihedral coordinates.
Thus the distinction between the two notions of
size is essential.
\end{example}

\subsection{The gap between positive weights}
\label{sub:asymptotic}

For a nonnegative $X$ fix an ordered group $\Gamma$
containing its values. Suppose $X$ is nonzero and
put $I=\{s:X(s)=0\}$ and $p=\min\{X(s):X(s)>0\}$. The asymptotic
formulation in \cite[\S1, pp.~1--2]{BGasym} fixes
the positive weights and asks for refinement when
the other parameters are sufficiently small compared
with them. More precisely one asks for an integer
$m\ge1$ such that every $L$ in the same group with
\begin{equation}\label{eq:naive}
     L(s)=X(s)\quad (s\notin I),\qquad
     0\le m L(i)<p\quad (i\in I)
\end{equation}
refines the prescribed cells. The affine statement
there concerns the cells in $V_X$. The distinction
between real weights and general ordered groups
matters for this particular formulation. In
\cite[Remark~6.10(ii), p.~29]{BGasym} the choice of
$m$ uses a multiple of the positive difference of
the two end weights exceeding a specified positive
weight. This need not be possible in $\Gamma$.
The arrangement statements of
\cite[Theorems~6.5 and 6.9]{BGasym} keep the
difference as a separate comparison.

\begin{corollary}[Exact asymptotic conditions]\label{cor:asymptotic}
Let $X=(B,0,C)$ be as in Theorem~\ref{th:middle}.
When $B>C>0$ there is an $m$ in~\eqref{eq:naive}
giving refinement on the lowest cell if and only if
\[
             k(B-C)\ge C\quad\text{for some integer } k>0 .
\]
The same criterion applies to each size and to the
whole group in this case.

For real parameters and $B>C>0$, a positive
integer $m$ gives refinement on $D_r$ exactly when
\[
               m(B-C)\ge j_r C,\qquad m\ge n-r-1 .
\]
For $B>0=C$ the exact bound on $D_r$ is $m\ge j_r+1$.
For $B=C>0$ it is $m\ge n-1$ at any fixed count of
nonidentity dihedral coordinates. For the whole group
use the size-zero bound, and for the largest value
use size $n$. These bounds remain sufficient in arbitrary
ordered groups.
\end{corollary}
\begin{proof}
For distinct positive ends, $b=B$, $c=C$ and
$ma<C$. Thus $m(B-C)\ge j_r C$ implies
$B>C+j_r a$, and $m\ge n-r-1$ gives the residual
condition whenever needed. Conversely, for real
weights if a bound fails one can take $a$ sufficiently
close to $C/m$ from below to violate the corresponding
strict inequality. When $C=0$ both $a$ and $c$ can
approach $B/m$ from below and the comparison uses
$c+j_r a$. For tied positive ends apply
\eqref{eq:tiedsharp} directly. Finally if
$k(B-C)<C$ for every $k$, take $a=B-C$. Then
\eqref{eq:naive} holds for every $m$, but
$B\le C+(n-1)a$. Conversely the existence of $k$
permits $m\ge\max(j_r k,n-1)$.
\end{proof}

\begin{example}[A fixed ordered weight]\label{ex:lexgap}
In $\widetilde C_2$ take $\Gamma=\Z^2$ in lexicographic
order. Fix weights $(1,1)$ and $(1,0)$ at nodes
$0$ and $2$, respectively. Change the middle weight from $(0,0)$ at $X$ to
$(0,2)$ at $L$.
Condition~\eqref{eq:naive} holds for every $m$.
Nevertheless
\[
             02\sim_R^L 0210,\qquad
             02\notin V_X,\qquad 0210\in V_X .
\]
Indeed take $r=2$ in Lemma~\ref{lem:supportedge}.
Then $x_2=02$, $z_2=2010=0210$, $\rho_2=2$, and
the coefficient at degree $(0,1)$ is $-1$.
At $X$ the words have support sizes one and two.
One may also see the equivalence at $L$ directly
from \cite[Theorem~5.3 and Table~1]{Guilhot}, using
the $\widetilde C_2$ formula in
Section~\ref{sub:affinput}. The factor $02$ has value
$b+c$, strictly above $2b-a$ for the factor $010$.
Neither finite rank-two longest word of length four
occurs, so $02,021,0210$ all have value $b+c$.
At $X$ the two dihedral coordinates distinguish
the sizes by~\eqref{eq:zero}. Thus this example
also follows from rank-two affine results alone.

The same issue concerns a bound uniform over all
integral wall weights. Given $m$, take $C=2m+1$,
$B=C+1$ and $a=2$. The same pair crosses even
though $ma<C$. In this last family $X$ varies with
$m$. For each fixed real $X$ the preceding corollary
gives the required bound.
\end{example}

We give a general criterion for interpreting
\eqref{eq:naive}. It applies to any one side and
any union of $X$-cells on that side.

\begin{proposition}[Small changes in an ordered group]\label{prop:infsmall}
Suppose a finite complete arrangement gives constancy
of the chosen partition on facets and refinement under
incidence. Let
\[
      G_p=\{\gamma\in\Gamma:k|\gamma|<p
                               \text{ for every integer }k>0\}.
\]
There exists an $m$ ensuring the chosen refinement
in~\eqref{eq:naive} if and only if refinement holds for every
change of the zero coordinates to nonnegative elements
of $G_p$, fixing all positive coordinates. Thus it
suffices to test the finitely many sign patterns
realized by these changes. The test is automatic
when no nonzero value of a defining form at $X$
lies in $G_p$.
\end{proposition}
\begin{proof}
Necessity is immediate. For sufficiency fix integral
defining forms. For each $\lambda$ with
$X(\lambda)\notin G_p$ choose $k_\lambda>0$ with
$k_\lambda|X(\lambda)|\ge p$. Choose $m\ge1$
at least the maximum of $k_\lambda$ times the sum
of the absolute coefficients of the zero classes
in $\lambda$, over these forms. Then all their signs
are unchanged by~\eqref{eq:naive}, by the triangle
inequality. If all remaining forms vanish at $X$,
refinement follows from incidence. This proves the
last assertion and handles $G_p=0$.

Suppose $G_p\ne0$ and fix an $L$ as in~\eqref{eq:naive}.
It suffices to realize its signs by changes in $G_p$.
This is a convex subgroup, by applying the defining
inequalities with $2k$ to two summands. In the subgroup
$U$ generated by the finitely many simple values of
$X,L$, put $V=U\cap G_p$. The quotient $U/V$ is a
finitely generated torsion-free abelian group, hence
free. Choose a splitting and write each changed value
as $v_i+\tilde u_i$ with $v_i\in V$ and $\tilde u_i$
the chosen lift of $u_i\in U/V$.
Write $\bar I$ for the set of simple classes in $I$.
For a remaining form $\lambda$, its value is of the form
$v_\lambda+\tilde u_\lambda$ where
\[
  v_\lambda=X(\lambda)+\sum_{i\in \bar I}
                  \lambda_i v_i,\qquad
  u_\lambda=\sum_{i\in \bar I}\lambda_i u_i .
\]
The sums use the simple classes in $I$ with coefficients
$\lambda_i$. By the separation argument of
Lemma~2.1 of~\cite{SeriesII} choose an integral functional $f$
on $U/V$ preserving the signs of all $u_\lambda$
and $u_i$. Take $\delta\in G_p$ positive and greater
than all $|v_i|,|v_\lambda|$, for example by adding
their sum to any positive member of $G_p$. Replace
each changed value by $v_i+f(u_i)\delta$. These
values are nonnegative and in $G_p$. All remaining
signs agree, since the quotient sign determines
each nonzero quotient value and a zero quotient
leaves the original term in $V$. The first group
of signs is unchanged by the choice of $m$.
Constancy on facets finishes the proof.
\end{proof}

In particular an Archimedean value group, in which
positive multiples of any positive element eventually
exceed every given element, has $G_p=0$.
For any ordered group one can instead require that
each changed value be small compared with all nonzero
values of the defining forms at $X$, using the sums
of absolute coefficients in the proof. This version
always gives refinement under the hypotheses of
the proposition.

\begin{theorem}[Asymptotic refinement of the lowest affine cell]\label{th:affgap}
Let $W$ be an irreducible affine Weyl group, $X\ne0$
nonnegative and $\Gamma$ any totally ordered abelian group
containing its values. For each of the three sides
there exists an $m$ in~\eqref{eq:naive} ensuring
refinement throughout $V_X$, with precisely the
following exception, up to diagram symmetry.
\[
\begin{gathered}
 W\text{ of type }\widetilde C_n,\qquad
 X=(B,0,C),\qquad B>C>0,\\
 k(B-C)< C\quad\text{for every integer }k>0 .
\end{gathered}
\]
In the exception a single change of weight violates
refinement simultaneously for every $m$.
\end{theorem}
\begin{proof}
A positive $X$ requires no perturbation. When there
is only one distinct positive value every defining
form of the arrangement of Theorem~5.13 of~\cite{SeriesXII}
takes a multiple of $p$. Apply
Proposition~\ref{prop:infsmall}, in fact on the whole
group. By the affine diagrams
\cite[\S\S1.11--1.15]{LusztigBook},
the only remaining case with zero and two distinct
positive values is $\widetilde C_n$. For a zero
middle value use Corollary~\ref{cor:asymptotic},
with $a=B-C$ in the exception.

It remains to treat a zero end. Write
$X=(0,A,C)$, $A,C>0$. We show that $m=1$ works
for the lowest cell. For $L=(b,A,C)$, $0\le b<C$,
the weight of the longest element after deletion of
node $j$, $0\le j\le n$, is
\[
 D_j=jb+(n-j)C+
           \big(j(j-1)+(n-j)(n-j-1)\big)A .
\]
This follows from the two signed permutation
factors in Section~\ref{sub:supportinput}, with
the rank-zero terms omitted. Hence
$D_0-D_j=j(C-b)+2j(n-j)A>0$ for $j>0$.
Every spherical parabolic is contained in one of
these maximal parabolics. All letters of the one
obtained by deleting node zero have positive weight.
It is the unique maximizer, both at $X$ and at $L$,
and its shortest representative $d_P$ in
Theorem~5.16 of~\cite{SeriesII} is its longest element at
both weights. Thus the two lowest cells are identical
and so are all their minimal prefixes and partitions.
This proves the remaining case.
\end{proof}

In particular the conclusion of the introductory
theorem of \cite[p.~2]{BGasym} holds for the
nonnegative integer weights of its abstract, as well
as for all Archimedean groups. The exception concerns
its quantification over arbitrary ordered groups.

\subsection{Passing from parabolic prefixes to factors}\label{sub:prefixfactor}

We next compare two \emph{positive} end weights
that become equal. The segment of maximizing class sums
then has $n-1$ interior lattice points. The proof will use
a different criterion from the one in
Section~5.12 of~\cite{SeriesII}. We give the criterion for an
arbitrary Coxeter system.

For a spherical $K$ with positive simple weights write
$w=w_K$, $N=L(w)$, $H_K=h_{w,w,w}$. For $p,q^{-1}\in W^K$
write $C_{p w}=E_p C_w$, $C_{w q}=C_w F_q$ as in
Theorem~5.7 of~\cite{SeriesII}. These parabolic expressions only
require that $K$ be spherical. Indeed the triangular
change from $T_p C_w$ to $C_{p w}$ uses shorter
representatives by~\eqref{eq:induce}, so one can take
$E_p$ equal to $T_p$ plus terms on shorter representatives,
and likewise for $F_q$ on the right. In particular
\begin{equation}\label{eq:throughcolumn}
 Z_{p,q}=E_p C_w F_q=H_K^{-1}C_{p w}C_{w q}
\end{equation}
is integral and bar invariant. Compare the finite-source
columns of \cite[\S4.3]{TangAff}. For a quotient in
which every structure coefficient has degree at most $N$,
see also \cite[round~16, source descent, \S\S1,4, and
round~18, principal sector, \S3.4]{TangArchive}.
Here we bound the values only on the surviving indices
of one parabolic row. Write $J[N]$ for the leading ring
on the level $N$.

\begin{theorem}[A criterion using one parabolic row]\label{th:rowcut}
Assume {\rm(H1)--(H3)} at $L$ and let $I$ be a
two-sided lower set. Suppose $w\notin I$ and
\begin{equation}\label{eq:rowcondition}
        w\cdot q\notin I\quad\Longrightarrow\quad
                            \ba_L(w q)=N .
\end{equation}
Then the following hold.
\begin{enumerate}
\item Modulo $\HH_L[I]$, every $Z_{p,q}$ is a constant
integral combination of canonical elements of value $N$.
Its coordinates there are exactly those of
$t_{p w}t_{w q}$, restricted to the surviving indices,
where an input in $I$ gives zero in this assertion.
The ideal generated by $C_w$ in this quotient is
supported on the two-sided cell of $w$.
\item Every reduced product $p\cdot w\cdot q$ outside
$I$ has value $N$ and is two-sided equivalent to $w$.
\item If $I$ consists of indices of value strictly
greater than $N$ and $J_\C[N]=\C\otimes_\Z J[N]$
is generated as a two-sided ideal by $t_w$, then
the images of the $Z_{p,q}$ span the entire level
$N$ over the fraction field.
\end{enumerate}
\end{theorem}
\begin{proof}
Put $B=\{x:\ba_L(x)>N\}$. This is two-sided lower.
The intersection of $C_w\HH_L$ with $\HH_L[B]$
has basis the $C_{w q}$ with $w q\in B$, by
Section~\ref{sub:parind}. Hence
\[
          C_w\HH_L\HH_L[B]\subseteq\HH_L[I].
\]
In particular every $Z_{p,q}$ annihilates $\HH_L[B]$
on the right modulo $\HH_L[I]$.

All its canonical coordinates are on indices below
$w$ in the weak two-sided preorder. The value of $w$
is $N$ by~\eqref{eq:rowcondition}. On indices of value
$N$ the coordinates have degree at most zero, by
division by $H_K$ with leading term $v^N$. Hence they
are integers by bar invariance. Suppose a coordinate
on $B\setminus I$ survives. Choose $z$ there of
maximum coefficient degree $m$, necessarily nonnegative,
and put $e=\ba_L(z)$. Multiply on the right by the
signed canonical lift of the selector of the left
cell of $z$ in {\rm(H3)}. At coordinate $z$ and
degree $e+m$ the result is the nonzero leading
coefficient just chosen. Indeed every surviving
coordinate has degree at most $m$, and at equality
only inputs of value $e$ contribute by {\rm(H2)}.
This contradicts annihilation.

The coefficients at value $N$ are read at degree $N$
before division. The columns span the image of
$\HH_L C_w\HH_L$, by the two bases of the induced
ideals. More explicitly expand the left multiple of
$C_w$ in the $C_{p w}$ and then the right multiples
of $C_w$ in the $C_{w q}$. The support assertion
follows from {\rm(H1)}. For (2) the coordinate at
$p w q$ in $Z_{p,q}$ is one by length additivity
and the triangular expressions for $E_p,F_q$.

For (3), left multiplication by $t_w$ on the level
$N$ projects onto words beginning with $w$. Indeed the
standard operator $T_w$ has bound $N$, with equality
only at the full fold. The lower terms in $C_w$ have
smaller degree as operators by the finite longest
element formula, and the two triangular changes preserve
the leading matrix. Right multiplication selects the
corresponding suffixes. The complex ideal on $t_w$ is
therefore spanned by the products in (1), using the
idempotence of $t_w$. The same spanning holds over
$\Q$ by solving finite linear systems on the supports
of the finitely many products used for any one vector.
Now apply (1).
\end{proof}

\begin{remark}\label{rem:roworder}
No assertion about degrees of standard products with
two surviving inputs enters the criterion. In particular
one need not identify their leading coefficients before
taking the quotient. The distinction will be quantified
in Theorem~\ref{th:rawseries}.
\end{remark}

\subsection{A finite degree gap and a separation of alcoves}
\label{sub:negatives}

Here is the finite estimate that we need. Write $a>0$
for the middle weight of $B_n$, $c>0$ for the sign
change and $D_c=n(n-1)a+nc$, with $n\ge2$. Call a
signed permutation all negative if every entry is
negative. For a partition with $h$ rows and $c>(h-1)a$,
Tang computes the corresponding one-component Schur degree
and shows that the residue of the central projection is
supported on all-negative signed permutations
\cite[round~8, positive endpoint sources, (2.2), (3.2)
and (4.3)]{TangArchive}. We need the extremal values at
individual indices and witnesses on both sides of $c=a$.

\begin{lemma}\leavevmode\label{lem:finitegap}
The largest value away from the longest element is
$D_c-(2n-1)\min(a,c)$. If $c>a$, every index with that
value is all negative. In particular any index $d$
which is not all negative satisfies
\begin{equation}\label{eq:finitegap}
 D_c-\ba(d)\ \ge\
 \begin{cases}
     (2n-1)c,&c\le a,\\
     (2n-2)a+c,&c>a .
 \end{cases}
\end{equation}
Both bounds are sharp. Write $w_0$ for the longest
element and $s$ for the sign generator. For $c\le a$
equality holds at $w_0s$. For $c>a$ it holds at the
longest element of the standard $B_{n-1}$ obtained by
deleting the simple transposition farthest from $s$.
Each of these two elements has exactly $n-1$ negative
entries.
\end{lemma}
\begin{proof}
First take $a=1$, $c=t>0$ real and set
$D(t)=n(n-1)+nt$. The values are precisely the
$F_{\lambda,\mu}(t)$ of~\eqref{eq:schur}. Indeed for
integral weights this follows from
Section~\ref{sub:affinput}, since the regular module
has a filtration by left cell modules. The finite degree
tests and the comparisons in~\eqref{eq:schur} give the
same assertion for real weights by
\cite[Lemma~2.1 and Theorem~3.1]{SeriesII}.
Each individual index has a continuous value up to the
coordinate faces. Its linear form on a facet of the
finite tests projects to its value on each face by
refining towards the facet and applying
\cite[Theorem~4.5]{SeriesII}.

The longest element alone has value $D(t)$ by
\cite[Theorem~5.7]{SeriesII}. Its label is
$((n),\varnothing)$. For every label the gap
$D(t)-F_{\lambda,\mu}(t)$ is concave and nondecreasing,
since $F_{\lambda,\mu}$ is convex with slopes at most
$|\lambda|$. At $t=0$ the gap is nonnegative by continuity.
We also need the cases of equality there. Each mixed
term is bounded by the arm length plus the height of
the corresponding column in the other partition. Thus
for $i=|\lambda|$ and $j=|\mu|$,
\[
 \begin{aligned}
 F_{\lambda,\mu}(0)&\le
  \sum_r\lambda_r(\lambda_r-1)+\sum_r\mu_r(\mu_r-1)
              +\sum_l\lambda'_l\mu'_l\\
 &\le i(i-1)+j(j-1)+ij=D(0)-ij.
 \end{aligned}
\]
Only the two single rows $((n),\varnothing)$ and
$(\varnothing,(n))$ attain $D(0)$.

We estimate the gap at $t=1$. Take $\lambda_1=0$ if $i=0$. The ordinary
hook terms minus $n(\nu)$ in~\eqref{eq:schur} give
\[
 \sum_r\binom{\lambda_r}2+\sum_r\binom{\mu_r}2
                      -\sum_l\lambda'_l\mu'_l .
\]
At a box $(r,l)$ the respective mixed terms for $\lambda$ and
$\mu$ are bounded by
$\lambda_r-l+\mu'_l+\mathbf{1}_{r=1}$ and
$\mu_r-l+(\lambda'_l-1)_+$. Summing and using
$\sum_l(\lambda'_l-1)_+=i-\lambda_1$ gives
\[
 F_{\lambda,\mu}(1)\le
 \sum_r\lambda_r^2+\sum_r\mu_r(\mu_r-1)
                    +(i-\lambda_1)(j-1).
\]
If $ij>0$ this is at most $n^2-ij-n\le(n-1)^2$.
For $i=0$ a $\mu$ with several rows gives at most $n(n-2)$,
and $\mu=(n)$ gives $(n-1)^2$ by direct substitution.
For $j=0$ and $\lambda$ with $h\ge2$ rows we get
\[
 n^2-F_{\lambda,\varnothing}(1)
 \ge n^2-\sum_r\lambda_r^2+n-\lambda_1
 \ge 2n-2+h-1 ,
\]
since $\sum_r\lambda_r^2\le(n-1)^2+1$. Here a gap of
$2n-1$ requires $\lambda=(n-1,1)$.

Thus every label except $((n),\varnothing)$ has gap at least
$(2n-1)\min(1,t)$ by concavity up to $1$ and
monotonicity afterwards. Equality is attained by
$(\varnothing,(n))$ for $0<t\le1$ and by
$((n-1,1),\varnothing)$ for $t\ge1$. Their respective
values on these ranges are $n(n-1)-(n-1)t$ and
$(n-1)(n-2)+nt-1$ by~\eqref{eq:schur}.

Fix an index $d$ other than the longest and let
$G_d(t)=D(t)-\ba_{(1,t)}(d)$, writing the transposition
weight first. Consider the open set
\[
                  t>1,\qquad G_d(t)<2n-2+t .
\]
At every point of this set any label giving the value
of $d$ must have $\mu=\varnothing$, since otherwise
its gap has slopes at least one. The estimate for $h$
rows and monotonicity then force $t>h-1$. Thus every
mixed term for $\lambda$ is active, so the value is
$nt+g(\lambda)$ by~\eqref{eq:asymB}. Consequently
$G_d$ is continuous with only finitely many possible
values on this open set. It is constant on each
component. At a finite right endpoint the strict
inequality would still hold by continuity, since
$2n-2+t$ is increasing. If the set is nonempty, we obtain
\[
       \lim_{t\to\infty}\ba_{(1,t)}(d)/t
               =\ba_{(0,1)}(d)=n
\]
by homogeneity and continuity. In the decomposition
$(A_1)^n\rtimes S_n$ of Section~\ref{sub:middlerefine},
formula~\eqref{eq:zero} identifies this last value
with the number of negative entries. Thus $d$ is all
negative. This proves~\eqref{eq:finitegap} and covers
every index at the second value when $t>1$.

It remains to realize equality in both parts of
\eqref{eq:finitegap} with a positive entry. At $t=0$
right multiplication by $s$ preserves the value by
\eqref{eq:zero}, so $w_0s$ has value $D(0)$.
For $t>0$ this index cannot carry the longest label.
Every label other than the two single rows has
strictly positive gap at zero and gap at least $2n-1$
at one. Concavity makes its gap strictly larger than
$(2n-1)t$ throughout $0<t<1$. Hence $w_0s$ has the
value of $(\varnothing,(n))$ near zero, and throughout
this interval by continuity and separation from the
finitely many other values. Continuity includes $t=1$.
For $t>1$ the indicated parabolic longest element has
value $(n-1)(n-2)+(n-1)t$ by P12. Its gap is $2n-2+t$.

Finally rescale and realize the finite test signs,
including the displayed comparisons, to obtain the
assertions for ordered weights.
\end{proof}

For instance in $B_2$, with $u$ the transposition, the
two witnesses are $usu$ and $s$, of respective values
$2a-c$ for $c\le a$ and $c$ for $c>a$. In the latter
range the second value $2c-a$ occurs at the all-negative
element $sus$.

In $\widetilde C_n$ put
\[
 K=\{s_0,\ldots,s_{n-1}\},\qquad J=\{s_1,\ldots,s_n\},
 \qquad w=w_K,\quad h=w_J,\quad \omega=w_{K\cap J}.
\]
Thus $w$ acts by $x_i\mapsto1-x_i$ and $h$ by
$x_i\mapsto-x_i$. For a word $v$ write $\Omega(v)$
for the set of words with reduced factor $v$.

\begin{lemma}\label{lem:integervertex}
If $x$ has an all-negative parabolic prefix in $W_J$
and has suffix $w$, then $x\in\Omega(h)$.
The inverse assertion holds with prefix and suffix
interchanged.
\end{lemma}
\begin{proof}
Let $u$ be a point of the fundamental alcove and
$v=x(u)$. The prefix condition gives $v_i<0$ for
every $i$. The suffix gives
\[
      1/2<(x^{-1}u)_1<\cdots<(x^{-1}u)_n
\]
by the two finite sectors in the proof of
Theorem~\ref{th:middle}. Write
$v_i=-d_i+\epsilon_i u_{\pi(i)}$ with $d_i\in\Z$.
Then $d_i\ge0$ and
$(x^{-1}u)_{\pi(i)}=\epsilon_i(d_i+u_i)$.
Thus $\epsilon_i=1$ and $d_i\ge1$ for all $i$.

Put $p_i=1-d_i$. Each reflecting hyperplane through
$p$ separates the two alcoves. For coordinates and
sums this follows from $v_i<p_i\le0<u_i$.
For $i<j$ compare $v_i-v_j$ to $p_i-p_j=d_j-d_i$.
If $d_i<d_j$, then $\pi(i)<\pi(j)$, so
$v_i-v_j>d_j-d_i\ge1>u_i-u_j$. Otherwise
$\pi(i)>\pi(j)$, including in the tied case since
$u_i>u_j$. Thus $v_i-v_j<d_j-d_i\le0<u_i-u_j$.

The alcoves of the residue at the integer vertex
$p$ are the translates by $p$ of the alcoves in
$W_J\mathfrak a$. Take the two incident alcoves reached
very near $p$ from $u$ and from $v$. They are opposite
there. Between them insert a minimal gallery of type
$h$. This gives a minimal gallery from the base to
$x\mathfrak a$. Indeed the other hyperplanes are
crossed exactly once if separating and never otherwise.
For each normal the scalar at $p$ lies between the
scalars at $u$ and $v$, as just verified. Thus any
level different from that at $p$ lies on at most one
of the two segments towards $p$. Take generic segments
to avoid simultaneous crossings away from $p$. Thus $h$ is a
reduced factor.
\end{proof}

\begin{example}\label{ex:integervertex}
In rank $n=3$ take $x(u)=(-1+u_1,-2+u_3,-2+u_2)$.
Its finite prefix at the origin is all negative,
but is not $h$. The inverse image of $u$ is
$(1+u_1,2+u_3,2+u_2)$. The vertex $(0,-1,-1)$
gives an occurrence of $h$ in a minimal gallery.
\end{example}

\subsection{The exact region at tied positive ends}\label{sub:tiedends}

Fix $X=(B,A,B)$ with $A,B>0$. Following
Section~\ref{sub:negatives} put
\[
 V=\Omega(w)\cup\Omega(h),\qquad
 P_j=S\setminus\{s_j\},\qquad v_j=w_{P_j}
      \quad(0\le j\le n).
\]
Here $w=v_n$, $h=v_0$. At a positive weight
$L=(b,a,c)$ write
\begin{equation}\label{eq:topvalues}
 N_j=L(v_j)=n(n-1)a+nc-j(c-b)-2j(n-j)a .
\end{equation}
These are the longest weights of the maximal finite
standard parabolics. In particular $V=V_X$. First
take $c>b$, and write
\[
 \delta=c-b,\qquad N=N_n,\qquad
 I=\Omega(h)=V_L,\qquad U=\Omega(w)\setminus I .
\]
Diagram reversal will cover the other side.
The letter $I$ in this subsection denotes a set of
indices in the group. Write $\mathcal P$ for the row
of all elements with prefix $w$. We first compute the
maximum on $\mathcal P\setminus I$ using finite parabolic
generation. The calculation of the full row in
Section~\ref{sec:spherical} will give a second proof.

\begin{proposition}[The range on the opposite row]\label{prop:opprow}
For $c>b>0$, $a>0$,
\begin{equation}\label{eq:rowmax}
       \max_{\substack{x=w\cdot q\\x\notin I}}\ba_L(x)
                    =\max(N,N_1)=N+(n-1)(\delta-2a)_+ .
\end{equation}
The same element attains the maximum for every
such weight. Namely, put
\[
     \tau=w_{\{s_2,\ldots,s_{n-1}\}},\qquad
     z=w\tau h_2 ,
\]
where $h_2$ is as in Section~\ref{sub:affstep} and
$\tau=1$ for $n=2$. Then
\begin{equation}\label{eq:opprow}
     z\sim_R^L w\ \Longleftrightarrow\ \delta\le2a,
     \qquad
     z\sim_L^L v_1\ \Longleftrightarrow\ \delta\ge2a .
\end{equation}
\end{proposition}
\begin{proof}
The expression for $z$ has reduced prefix $w$ and
reduced suffix $v_1=s_0 h_2$. Indeed the intersection
of $K$ and $P_1$ has longest element $s_0\tau$, and
\[
          z=w(s_0\tau)v_1 .
\]
After removing the intersection longest element on
either side the remaining factor is a shortest
representative for the other parabolic. In particular
$z$ contains just $n-1$ occurrences of $s_n$, so
$z\notin I$. By {\rm(H1)} and P12,
$\ba_L(z)\ge\max(N,N_1)$. Observe that
$N_j\le N_1$ for $1\le j<n$ since $j(n-j)\ge n-1$.

For the upper bound we use finite parabolic generation
from Section~\ref{sub:affinput}. Take positive integral weights
and suppose $x=w\cdot q\notin I$ has value
$e>\max(N,N_1)$. Every finite parabolic index of
value $e$ must lie in $W_J$, by~\eqref{eq:topvalues}
and P12. Every such index is all negative. In fact,
if $c\le a$ then $(2n-1)c>n\delta=N_0-N$, and if
$c>a$ then $(2n-2)a+c>(2n-2)a+\delta=N_0-N_1$.
Apply~\eqref{eq:finitegap} in the two cases.

Put $\mathcal J_e=\C\otimes_\Z J[e]$. There is a finite
parabolic index $d$ of value $e$ and an index $y$ on this
level with $t_x t_y t_d\ne0$. Indeed, the selectors in
{\rm(H3)} give local units by summing over the finitely
many cells needed on either side of any finite support.
If all these products vanished, $t_x\mathcal J_e$ would
kill each finite source unit. Since the units generate
$\mathcal J_e$ as a two-sided ideal, this would give
$t_x\mathcal J_e=0$, contrary to {\rm(H3)}.

Choose $u$ with nonzero coefficient in this product.
By {\rm(H2)} twice, $u\sim_R x$ and $u\sim_L d$.
The parabolic projections of Section~\ref{sub:parind}
therefore give
\[
   \pi_K(u)\sim_R w \ \text{in } W_K,\qquad
   \rho_J(u)\sim_L d \ \text{in } W_J .
\]
The first equivalence gives $\pi_K(u)=w$ since the
longest element forms a singleton cell. The second
gives $\ba_L(\rho_J(u))=e$ by P12 and {\rm(H1)}.
Thus $u$ has prefix $w$ and an all-negative parabolic
suffix in $W_J$. Lemma~\ref{lem:integervertex} applied
to $u^{-1}$ puts $u$ in $I$. This contradicts $u\sim_R x$
since $I$ is a two-sided cell and $x\notin I$.

For a positive ordered weight apply
\cite[Theorem~3.1 and Lemma~2.1]{SeriesII} to $x$ and
the comparisons with $N,N_1$. The same finite signs,
including the order $c>b>0$, are realized at positive
integral weights. The set $I=\Omega(h)$ is unchanged,
so the upper bound follows at $x$.

Thus $z$ attains the maximum in~\eqref{eq:rowmax}.
Its prefix and suffix comparisons become equivalences
precisely at equality of the corresponding values,
by {\rm(H1)} and P12. Since $N_1-N=(n-1)(\delta-2a)$,
this gives~\eqref{eq:opprow}.
\end{proof}

\begin{example}\label{ex:opprow}
For $n=3$ one may take $w=010121012$ and
$z=w\cdot323$. Its suffix of type $P_1$ is $0\cdot2323$.
In fact $w$ has suffix $02$. With $a=2$, $b=3$ and $c>b$
one has $N=21$, $N_1=2c+7$ and
\[
       \ba_L(z)=21+2(c-7)_+,\qquad
       z\sim_R w\iff c\le7,\qquad z\sim_L v_1\iff c\ge7 .
\]
Thus at $c=7$ both equivalences hold, and at $c=6,8$
only the first and second, respectively, hold. The element
$v_1$ is outside $V$ throughout.
\end{example}

\begin{theorem}[Tied positive end weights]\label{th:endwall}
For $X=(B,A,B)$, $A,B>0$, and arbitrary nonnegative
ordered $L=(b,a,c)$ the following conditions are
equivalent.
\begin{enumerate}
\item $L$ refines $X$ on $V$ for any specified one of
the three partitions.
\item $V$ is a union of $L$-cells for any specified
one of the three partitions.
\item $V$ is two-sided lower at $L$.
\item $a,b,c>0$ and $|b-c|<2a$.
\end{enumerate}
For every complete finite arrangement giving constancy
of the partitions on facets, all three generation
formulas at $X$ hold on $V$. In the part $0<c-b<2a$ the two
two-sided cells in $V$ are $I,U$, of values $N_0,N$
respectively. The leading table on each of these
cells and all three partitions there are constant
throughout this region. To get the right cells in
$U$, take the nonempty differences
\begin{equation}\label{eq:subtract}
                  R_y^X\setminus I
\end{equation}
over the right $X$-cells of $V$. Use inversion on the
left and diagram reversal for $0<b-c<2a$.
\end{theorem}
\begin{proof}
A zero weight violates (2). Choose a maximizing
longest element at $X$ having that simple reflection
as a descent. A step by that reflection leaves $V$,
by length, and stays in the $L$-cell on the relevant
side. For $c>b$ with $\delta\ge2a$ use $z,v_1$ in
Proposition~\ref{prop:opprow}. The latter has neither
of the two factors defining $V$, by support. Invert
for the right side. These arguments also rule out
(1) and (3). At positive tied ends use
Theorem~5.7 of~\cite{SeriesII} directly.

Suppose $0<\delta<2a$. By Proposition~\ref{prop:opprow}
and the prefix lower bound, condition~\eqref{eq:rowcondition}
holds. By Theorem~\ref{th:rowcut}(2) all indices in $U$
have value $N$ and belong to the two-sided cell of $w$.
To exclude extra indices and to control multiplication we
will use just one row and its inverse. This avoids any
assumption on which other cells have the numerical value $N$.

\smallskip
\noindent\emph{The universal ideal.}
Work over the Laurent ring of the three independent
parameters, using an injective lexicographic refinement
of $X$ with $c>b$. By Theorem~5.21 of~\cite{SeriesII},
$V$ is two-sided lower there. For each index of $V$,
choose a reduced factorization through $w$ or $h$,
using $h$ on $I$. The corresponding elements
\eqref{eq:throughcolumn} are triangular, supported
on $V$, and supported on $I$ for the choices through
$h$. By induction on length the ideals generated by
$C_w,C_h$ and by $C_h$ alone have the canonical bases
on $V$ and $I$, respectively. The two triangular families
are nested and extend to a basis over the Laurent
ring by adjoining the standard vectors outside $V$. The generators themselves have
the universal finite longest element formulas.
Consequently these bases specialize to bases of the
same generated ideals at every positive weight.
Throughout our region the ideal on $C_h$ specializes
to $\HH_L[I]$, by the same argument at the lowest
cell. Modulo this ideal the ideal on $C_w$ thus has a
triangular basis with leading indices exactly $U$.

\smallskip
\noindent\emph{Products of a row and its inverse.}
Write
\[
                D=\mathcal P\setminus I,\qquad
                E=D\cap D^{-1}.
\]
Both sets are independent of the weight in the region.
In the leading ring, $t_u t_v^*$ for $u,v\in D$ is
supported on $E$. Indeed the ordinary product has
prefix and suffix $w$ in every output, and $I$ has
value $N_0>N$. We claim that these products are
constant throughout the region.

Fix a primary weight $L$ there and use opposite
lexicographic perturbations $Y,Z$ as in
Section~\ref{sub:priorXIII}. The three weights satisfy
{\rm(T)} and remain in the region by the strict
inequalities. In the primary level $N$ use the lift
$\xi=Y(w)$ in the common lattice. Apply the
orthonormalization of \cite[Lemma~6.2]{SeriesIII}
separately on $D,D^{-1},E$. Here are the details
that justify these restrictions. In the full Hecke
algebra $\HH$ of the common lattice, the two canonical
bases on $\mathcal P$ span the very same right
ideal $C_w\HH$, since $C_w$ has the common finite
formula. Thus the transition and its inverse on
these indices stay in $\mathcal P$. Similarly the
inverse row spans $\HH C_w$, and their intersection
has both bases indexed by $\mathcal P\cap\mathcal P^{-1}$.
On passing to the primary level the transition has
coefficients in $B_\chi$ by the relative comparison
in Section~\ref{sub:priorXIII}. The only indices of
$\mathcal P$ dropped are those of $I$ in that row,
since all other indices have value $N$. The same
holds on the inverse row and the intersection.
Thus the two $B_\chi$-spans coincide on each of
the three indicated sets. Under augmentation of
$B_\chi$ the same parabolic ideals and intersection
are obtained at $L$. Projection to the level leaves
unitriangular families supported on the three
respective sets, giving exactly their coordinate
spans by triangular inversion.

Denote the resulting bases on $D,E$ by $o_u,o'_d$,
respectively, and on $D^{-1}$ use $o_v^*$.
The last choice is valid by inversion of the
triangular coefficient bounds. The primary product
$o_u\circ o_v^*$ is supported on the common span
of $E$ by the same parabolic ideals. Every index of
$E$ has value $\xi$ in both orders. Therefore its
coefficients in the $o'_d$ have largest secondary
exponent at most zero in the $Y$-calculation, and
smallest at least zero in the $Z$-calculation.
Indeed the bounds apply first in the respective
canonical bases, and both triangular changes and
their inverses have strictly lower terms in the
corresponding order. At exponent zero one recovers
exactly the leading product in each order.
Augmentation gives the same product at $L$.
This proves the claim along each real segment in
the region. For each fixed coefficient only finitely
many comparisons are used to compute $h_{u,v^{-1},d}$
and extract the term at $N$, and at each crossing
the two directions of the segment give the preceding
opposite perturbations. The same comparisons,
including the inequalities of the region, are
realizable at integral weights for any ordered
weight. This proves the claim in full.

\smallskip
\noindent\emph{The individual rows.}
Take the minimal prefixes $y=pw$ in $V$ at $X$
ending in $w$. The other minimal prefixes end in
$h$ and their rows lie in $I$. For $q\in\mathcal C(w)$,
the products $yq$ add lengths and
\[
                  yq\in I\quad\Longleftrightarrow\quad wq\in I .
\]
Indeed use \cite[(5.3), (5.21)]{SeriesII}, the
latter at an injective refinement of $X$ with
larger $c$, where the lowest cell is $I$. Thus $U$
is the disjoint union over these $y$ of the sets
$\{yq:wq\in D,\ q\in\mathcal C(w)\}$. In particular
$y^{-1}\in D$.

At the same refinement Theorem~5.21(2) of~\cite{SeriesII}
gives
\[
                         t_y t_{wq}=t_{yq}\qquad(wq\in D).
\]
Here and below $wq$ in such a formula means a
reduced product. At outputs of value $N$ we can
replace $T_y$ by $C_y$ for this coefficient, since
all canonical products there have degree at most $N$
and the triangular corrections have negative degree.
Outputs at other values are excluded by {\rm(H2)}.
For these prefixes it follows that
\[
                         t_y^*t_{y'}=\delta_{y,y'}t_w .
\]
Indeed the left side is supported on $E$, and its
coefficient at $t_d$ is the inner product of $t_y t_d$
with $t_{y'}$ by {\rm(H3)}. The preceding formula
and disjointness of the rows give zero unless
$y=y'$ and $d=w$, when it gives one. By the
constancy just proved this identity holds in the
entire region.

Now $t_w$ is the selector for the row of $w$, by
the longest element formula and {\rm(H3)}. Every
$u\in D$ is right equivalent to $w$ by {\rm(H1)}.
Thus $t_y t_u$ has squared norm
$\tau_J(t_u^*t_y^*t_y t_u)=1$. Its coefficient at
$yq$, for $u=wq$, is one by Theorem~\ref{th:rowcut}(1)
and the triangular leading term of~\eqref{eq:throughcolumn}.
This proves $t_y t_{wq}=t_{yq}$ everywhere in the
region. The same theorem gives $C_{yq}$ modulo
$\HH_L[I]$ as the corresponding column. These
columns exhaust the leading indices $U$ of the
universal ideal in the quotient. By triangularity
they form a basis there. Thus $V$ is two-sided
lower. Since $I$ has a different value, $U$ is
exactly one two-sided cell.

The elements $t_y t_y^*$ are mutually orthogonal
idempotents of norm one and trace one. Each is a
signed distinguished basis element by {\rm(H3)},
and selects the row of $y$ since it fixes $t_y$.
Thus distinct $y$ give distinct right cells, and
each $yq$ above is in the cell of $y$ by {\rm(H2)}.
This proves~\eqref{eq:subtract}. To see constancy
of the full table, write the inputs as $t_y t_u$
and $t_{y'}t_v$ with $u,v\in D$. The middle product
$t_u t_{y'}$ is constant on $E$ in the sense just
proved. For $d\in E$, $t_d t_v$ is supported on $D$
and its coefficient at $t_j$, $j\in D$, equals
\[
                 \tau_J(t_d^*t_j t_v^*)=[t_d](t_j t_v^*).
\]
This too is constant, and the final multiplication
by $t_y$ is the fixed basis bijection above.
On $I$ the table is constant by Proposition~5.1
of~\cite{SeriesII} since $h$ has the unique
maximizing class sum. The partitions there are
fixed by Theorem~5.7 of~\cite{SeriesII}.

Every right cell in $I$ is contained in a right
$X$-cell. Indeed its partition agrees with that for a
lexicographic refinement of $X$ with $c>b$, to which
\cite[Corollary~5.22(1)]{SeriesII} applies. Together
with~\eqref{eq:subtract} this gives refinement on $V$,
also on the left by inversion and on both sides by
taking the join. For generation at $X$ each shortest
prefix in $V$ ends in exactly
one of $w,h$. Choose the incident side keeping that
element maximizing. The entire row is preserved by
Corollary~5.22(2) of~\cite{SeriesII}. Both sides occur
among incident chambers by positive generic perturbations.
Conversely each incident chamber can be represented by
a lexicographic refinement of $X$ towards that chamber.
Use inversion and the join for the other two assertions.

\smallskip
\noindent\emph{Comparison with the full numerical level.}
For completeness we record the sharper separation
available from the finite sources. Apart from $w$,
a finite parabolic index of value $N$ can occur
only in $W_J$ since $N_j<N$ for $1\le j<n$.
When $c\le a$ the proper values in $W_J$ are less
than $N$ by Lemma~\ref{lem:finitegap}, since
$n\delta<(2n-1)c$. When $c>a$, the proof of that
lemma bounds all proper values with label
$\mu=\varnothing$ apart from $((n-1,1),\varnothing)$
by $N_0-2na$. Indeed at $t=1$ they have integral
gap strictly larger than $2n-1$, and the gap cannot
decrease. The labels with $\mu\ne\varnothing$ have
gap at least $(2n-2)a+c$. Both bounds put these
values strictly below $N$, since $\delta<2a$ and
$\delta<c$. The sole possible coincidence is
\begin{equation}\label{eq:orderonly}
               N=N_0-(2n-1)a,\qquad n\delta=(2n-1)a .
\end{equation}
At positive integral weights every two-sided cell
meets a finite standard parabolic by Section~\ref{sub:affinput}.
Thus off~\eqref{eq:orderonly} we have
\begin{equation}\label{eq:secondcut}
                       \{x:\ba_L(x)=N\}=U .
\end{equation}
Indeed $w$ is the only such finite index, by P12.
As in Proposition~\ref{prop:opprow}, finite tests for
each fixed index extend this equality to ordered
weights. On~\eqref{eq:orderonly} the second finite
value of $W_J$ is $N$, attained outside $V$.
Thus constancy of the cell in the open region
allows an actual coincidence of numerical values.
\end{proof}

\subsection{The two sections at tied ends}\label{sub:endsplit}

Write $g=w\omega h$, with the two reduced expressions
$w\cdot(\omega h)=(w\omega)\cdot h$. The comparison
of $g$ with $w$ detects the tied-end wall,
as in \cite[proof of Theorem~5.11]{ZAffine} after
diagram reversal. We determine the full change
of a row and the extension of its two modules.
As above $X=(B,A,B)$ is positive, and
$0<c-b<2a$ with positive $L=(b,a,c)$.
Write $P_K^L=C_w^L\HH_L$, $P_J^L=C_h^L\HH_L$ for
the two induced right ideals. Use $V_D^L$ for a
cell module as before.

\begin{theorem}[The rows and their integral extension]\label{th:endsplit}
Of the $2^n n!$ right $X$-cells in $V$, exactly
$2^{n-1}n!$ stay single right cells at $L$. Their
minimal prefixes end in $h$. Each remaining row,
with minimal prefix $y=p w$, splits into precisely
two right cells. They have shortest elements $p g$
and $p w$, of values $N_0$ and $N$, respectively.
Writing $D_y=R_y^X\setminus I$, the exact sequence
of right modules for this row is
\begin{equation}\label{eq:endsplit}
  0\longrightarrow P_J^L
       \xrightarrow{\ \iota\ } P_K^L
       \longrightarrow V_{D_y}^L\longrightarrow0,
        \qquad \iota(C_h^L)=C_g^L .
\end{equation}
The first term is the module of the other cell in
the row. The sequence is split over the parameter
ring, and is obtained from one sequence over the
Laurent ring on the three independent parameters.
Evaluation at $X$ gives the filtration of $V_{R_y^X}^X$
with the same two sections evaluated there.
For the two-sided cell $V$ one obtains the two
sections on $I,U$ in that order, preserving both
actions and internal products. The left versions
follow by inversion.

After augmentation let
$R=\Z[t_1^{\pm1},\ldots,t_n^{\pm1}]$ be the group
ring of the translations by the coordinate vectors.
On restriction to translations the sequence becomes
\begin{equation}\label{eq:endsupport}
 0\longrightarrow R
   \xrightarrow{\ \prod_{i=1}^n(1+t_i)\ } R
   \longrightarrow R/\big(\textstyle\prod_{i=1}^n(1+t_i)\big)
   \longrightarrow0 .
\end{equation}
In particular the augmented filtration of a row with two sections is nonsplit as a sequence
of group modules,
even after passing to a field.
\end{theorem}
\begin{proof}
The count at $X$ and at the lowest level for $L$
is Guilhot's theorem in Section~\ref{sub:affinput}.
By diagram reversal half the minimal prefixes at
$X$ end in each of $w,h$. The two possibilities
are disjoint since the full diagram is infinite.
Those ending in $h$ keep their whole rows. Every
other row meets $I$, by completing its shortest
element to the longest in its right coset modulo
$W_J$. The count therefore allows just one right
cell of $I$ in each such row.

The word $g$ is a minimal prefix in $I$. A prefix
ending in $h$ must already use all $n$ occurrences
of $s_n$ in $g$. It also has prefix $w$, since
$w$ is the unique minimal prefix of $g$ in $V$.
Thus its part preceding the terminal $h$ is in $W_K$
and uses $s_0$ exactly $n$ times. Its length is at
least $n(n+1)/2$, the length of the shortest signed
permutation with all signs negative by
Section~\ref{sub:supportinput}. This is $\ell(w\omega)$.
Hence that prefix is $g$ itself.

For $y=p w$ minimal in $V$ and $q\in\mathcal C(w)$,
\begin{equation}\label{eq:keepfactor}
                    yq\in I\quad\Longleftrightarrow\quad wq\in I .
\end{equation}
The products add lengths by~\textup{(5.3)} of~\cite{SeriesII} at $X$.
Apply~\textup{(5.21)} of~\cite{SeriesII} at a positive refinement
with larger $c$, whose lowest cell is $I$. Now $p g$
is minimal in $I$, since any prefix in $I$ has prefix
$y$ and deleting $p$ would give a prefix of $g$ in $I$.
This proves the two shortest-element assertions.

For the module calculation, omit the superscript
on the canonical basis. At $y=w$ the span in $P_K^L$
of its high row is $C_g\HH_L\simeq P_J^L$ with the
stated map by Theorem~5.7 of~\cite{SeriesII}. The other
section is the quotient. In general, for $wq\in U$,
$q\in\mathcal C(w)$, we claim
\begin{equation}\label{eq:endoisometry}
                  E_p C_{wq}= C_{y q}\pmod{\HH_L[I]} .
\end{equation}
By Theorem~\ref{th:rowcut} this is the assertion
$t_y t_{w q}=t_{y q}$ on the level of $U$.
This identity was established in the proof of
Theorem~\ref{th:endwall} using the constant
products of a row and its inverse. Left multiplication by $E_p$ modulo
$\HH_L[I]$ thus identifies the quotient in the
row of $w$ with the based right module on $D_y$,
by~\eqref{eq:keepfactor}. The high row in either
case has module $P_J^L$.

The first map in~\eqref{eq:endsplit} has a common
formula at all positive weights. Put $M=J\cap K$.
Then
\begin{equation}\label{eq:endmap}
 C_g=\frac{C_w C_h}{H_M}
     =\sum_{\substack{q\in W_J\\q^{-1}\in W^M}}
               v^{L(q)-L(\omega h)} C_w T_q .
\end{equation}
Indeed use the parabolic expansion of $C_h$ and
$C_w C_\omega=H_M C_w$. Every representative $q$
in the sum is shortest also on the left modulo
$W_K$, so the bar invariant expression is triangular
with leading index $g$. Start at an injective
weight in the region. The injection and its cokernel
are split as modules over the Laurent ring, and
\eqref{eq:endmap} specializes the injection exactly.
At $X$ the middle module is the module of $R_y^X$
by Theorem~5.7 of~\cite{SeriesII}. For $V$ itself use
the two ideals generated respectively by $C_h$
and by $C_h,C_w$ over the same ring. Their bases
and quotient specialize by the triangular argument
in Theorem~\ref{th:endwall}, with the larger ideal
at $X$ given by the two maximizing longest elements.
This gives the claimed bimodule comparison.

Finally the two augmented induced modules are the
permutation modules on the coset spaces
$W_J\backslash W$ and $W_K\backslash W$ with action
on the right. Identify $W_D x$ with $x^{-1}p_D$,
where $p_J=0$ and $p_K=(1/2,\ldots,1/2)$. Each
is free of rank one over $R$. In~\eqref{eq:endmap}
the coset at zero maps to the sum of the $2^n$
points with coordinates $\pm1/2$, each once since
the stabilizer of $p_K$ in $W_J$ is $W_M$. The
right action of $t_i$ subtracts the $i$-th coordinate
vector. This gives~\eqref{eq:endsupport}. Over any
field the cokernel is nonzero and is torsion over
the Laurent domain, so cannot be a direct summand
of the middle module.
\end{proof}

\begin{example}\label{ex:endsplit}
For $n=2$ take $w=0101$, $h=2121$ and $g=0101212$.
The row with prefix $0101$ splits off the row
with prefix $0101212$. On translations the generator
of the latter maps to $1+t_1+t_2+t_1t_2$.
Of the eight original right cells, four split.
Thus $V$ has twelve right cells at $L$. For the
rank-two cell description compare
\cite[Theorem~5.3]{Guilhot} and \cite{GPC}.
\end{example}

\subsection{Sharp differences before passing to the quotient}
\label{sub:rawseries}

The strict separation of the old maximal face from smaller
fold vectors does not by itself give the two-input estimate
of Lemma~5.31 of~\cite{SeriesII}. Even the diagonal coefficient
of a square can be too large. The following family separates
three standard degrees from the canonical bound at one
index.

Let $n\ge3$, $a,b>0$, $c>b$, and retain $N=n(n-1)a+nb$,
$\delta=c-b$. In words below write a node number for its
reflection. Set
\[
        \rho=s_n s_{n-1}\cdots s_1 s_0 s_1,\qquad
        x=w\rho^{n-1},\qquad y=w h w .
\]
Recall $D_x(L)$ from Section~\ref{sub:properties}.

\begin{theorem}[Three standard degrees]\label{th:rawseries}
The elements $x,y$ are involutions with $x\in U$,
$y\in I$. At all positive weights with $c>b$ one has
\begin{align}
 D_x(L)=\deg_L [T_y]T_x T_y
         &=N+(n-1)\delta,\label{eq:rawone}\\
 \deg_L[T_y]T_x^2
         &=N+(n-2)\delta,\label{eq:rawtwo}\\
 \deg_L[T_x]T_x^2
         &=N+(n-3)\delta+2(\delta-(n-1)a)_+ .
                  \label{eq:rawthree}
\end{align}
The largest degree of the whole square $T_x^2$ is the
larger of the last two numbers.
In particular when $0<\delta<2a$ these three standard
degrees, in order, differ from $\ba_L(x)=N$ by
$(n-1)\delta$, $(n-2)\delta$, $(n-3)\delta$.
For $n\ge4$ even the last difference is positive.
\end{theorem}
\begin{proof}
Use $u$ in the fundamental alcove. Then
$\rho(u)=(u_1,u_3,\ldots,u_n,u_2-1)$, so
\[
 x(u)=(1-u_1,2-u_2,\ldots,2-u_n),\qquad
 y(u)=(2-u_1,\ldots,2-u_n).
\]
These are involutions. For $x$ there are $3n-2$
separating coordinate hyperplanes of the form $2u_i=k$.
Each pair of indices contributes four separating
hyperplanes with equations $u_i\pm u_j=k$.
For a pair involving the first position there are
two for each sign. For the remaining pairs there
are three for the sum and one for the difference.
For $y$ the counts are $3n$ and four per pair.
Thus the following expressions add lengths.
\[
          x=w\cdot\rho^{n-1},\qquad
          y=(w\omega)\cdot h\cdot(\omega w).
\]
Indeed the indicated expressions including the
concatenation of the copies of $\rho$ have lengths
$\ell(x)=2n^2+n-2$ and
$\ell(y)=2n^2+n$. There are $n-1$ letters $s_n$
in $x$, which excludes a factor $h$.

For a fold vector write $p,q,r$ for the numbers of
folds at node zero, the interior nodes taken together
and node $n$. Every path has
\begin{equation}\label{eq:threecounts}
              q\le n(n-1),\qquad p+r\le n .
\end{equation}
Apply the sharp bound with primary weights $(0,1,0)$
and $(1,0,1)$, taking length second so that all folds
are allowed. For multiplier $x$ we have $r\le n-1$,
giving the upper bound in~\eqref{eq:rawone}.

\smallskip
\noindent\emph{Paths attaining three successive values.}
Put $A_i=1-u_i$ and $B_i=2-u_i$.
Read the following blocks in the indicated order
for left multiplication, using $x=x^{-1}$. Start
with the blocks
\[
       B'_0=0,\qquad
       B'_i=i\ (i-1)\ \cdots\ 1\ 0\ 1\ \cdots\ i
                             \quad (1\le i<n)
\]
of $w$, followed by $n-1$ copies of
$n\ (n-1)\ \cdots\ 1\ 0\ 1$.
A left descent at the current point $v$ means
$v_1>1/2$ for node zero, $v_i<v_{i+1}$ for
$0<i<n$ and $v_n<0$ for node $n$.
Cross positions not marked for folding.

Start at $x(u)$ or $y(u)$. Fold $B'_0$. In $B'_1$
fold the first $1$ and fold $0$ only for start $x$.
The two states after $B'_1$ are
$(B_2,A_1,B_3,\ldots,B_n)$ and
$(B_2,-A_1,B_3,\ldots,B_n)$, respectively.
For $i\ge2$ fold the first $1$ and the ascending
letters $2,\ldots,i$ of $B'_i$. The state becomes
\[
     (B_{i+1},-A_i,\ldots,-A_2,\ \pm A_1,\
                                      B_{i+2},\ldots,B_n).
\]
Indeed the descending crossings bring $B_{i+1}$
next to $B_i$, and crossing $0,1$ puts $-A_i$
at the head of the increasing tail.

In the first copy of $\rho$ cross $n$ for start
$x$ and fold it for start $y$. Both paths are now
at $(B_n,-A_{n-1},\ldots,-A_1)$.
For copy $j$, $1\le j\le n-1$, the general rule
after that initial choice is to fold the initial
letters down to $j+1$, cross $j,\ldots,0$ and
fold the last $1$. In particular the later copies
start by folding $n$. The state after copy $j$ is
\[
          (B_{n-j},\ldots,B_n,-A_{n-j-1},\ldots,-A_1)
\]
with an empty final list for $j=n-1$. This follows
by bringing $-A_{n-j}$ to the first position and
reflecting it there. Thus the output is $y$.
For start $x$ one further option in the last copy
is to cross $n,\ldots,1$ and fold $0,1$. This
brings $A_1$ to the first position and gives
output $x$. Let $h_x$ count the occurrences of $x$
among the initial and final indices. For the three paths
$y\to y$, $x\to y$ and $x\to x$ the fold counts are
\[
          (p,q,r)=\big(1+h_x,n(n-1),n-1-h_x\big).
\]
All indicated folds are descents by the displayed
states. Taking $h_x=0$ proves~\eqref{eq:rawone}.

\smallskip
\noindent\emph{The square.}
For $T_x^2$ a path folding all occurrences of $n$
stays in $W_K x$, so its output cannot be $y$.
Indeed $y x^{-1}$ is a nontrivial translation.
Thus~\eqref{eq:threecounts} and the path with $h_x=1$
prove~\eqref{eq:rawtwo}. For output $x$
one has $r\equiv n-1\bmod 2$, by counting the
occurrences of $s_n$ modulo two in the two inputs
and the output. Hence if $r<n-1$ the path with $h_x=2$
is optimal at this output.

It remains to bound the paths with $r=n-1$ at
every output. At the end of the $w$ part of such
a path the state is $d\rho^{n-1}$ with $d\in W_K$.
The last $n-1$ coordinates at this point must all
be negative. In fact, just before copy $j$ the last
$n-j$ coordinates must be negative. Argue backwards.
Before the final copy the last coordinate has to be
negative to fold $n$. In an earlier copy it is also
negative. To have the required negative tail after
the copy, inspect the descending comparisons from
$n-1$ down to $j+1$. At each comparison the right
coordinate is negative. A nonnegative left coordinate
would have to cross, leaving a nonnegative entry in
a position not touched again in the copy. The extra
final $1$ does not touch the required tail. This
proves the assertion.

Now $\rho^{n-1}(u)=(u_1,-A_2,\ldots,-A_n)$.
The negative tail forces $d$ to permute positions
$2,\ldots,n$ without sign changes about $1/2$
and to leave the first position fixed with either
choice of sign. The largest weight attainable in
the first part at that state is $L(d)$, since it
is the top degree of $[T_d]T_w^2$. Indeed
$[T_d]T_w^2=[T_w]T_{d^{-1}}T_w$ by the standard
trace. On the right one can fold every letter,
since $w$ is longest, and any crossing loses
weight, as in Corollary~5.5 of~\cite{SeriesII}.
Thus the first part contributes at most
$b+\binom{n-1}2a$.

Before copy $j$ the first $j$ coordinates are
positive. The first is $u_1$ or $A_1$ and the
others are among the $B_i$. Indeed this holds for
$j=1$. The descending comparisons purely inside
the negative tail bring a negative entry to
position $j+1$. All comparisons $j,\ldots,1$
must cross. Node zero must cross as well. This
gives a new $B_i$ followed by the old first entry,
so the last $1$ must cross too, proving the induction.
There are at most $n-1-j$ interior folds in the
copy. Hence the largest possible weight for $r=n-1$
is bounded by
\[
 b+2\binom{n-1}2a+(n-1)c
          =N+(n-1)\delta-2(n-1)a .
\]
Equality is attained at output $x$. Take
$d=s_0\tau$ and the top finite coefficient at
this $d$. Starting with the tail
$-A_n,-A_{n-1},\ldots,-A_2$, fold every comparison
inside the negative tail. At each copy the tail
is increasing, the first entry of the tail is
removed, and its reflected value is inserted in
second position. The final point is $x(u)$.
This proves~\eqref{eq:rawthree} and the assertion
for the whole square. All degree calculations use
positive top coefficients of paths. The last
comparison follows from Theorem~\ref{th:endwall}.
\end{proof}

\begin{example}\label{ex:rawfour}
Take $n=4$, $a=b=100$ and $c=101$. With node
numbers as above, $x$ is
\[
             0101210123210123\,(432101)^3 .
\]
Both inputs and the output at $[T_x]T_x^2$ belong to
$U$. The three degrees in~\eqref{eq:rawone}--\eqref{eq:rawthree}
are $1603,1602,1601$ in that order, strictly between
$\ba_L(x)=1600$ and $\ba_L(y)=1604$.
At the equal weight $100$ the maximizing segment has
three interior lattice points. The extra condition
\textup{(5.28)} of~\cite{SeriesII} fails here. In
its notation take $K$ as the maximizing subset and
\[
  \lambda=(3,12,1),\qquad \beta=(2,12,2),\qquad
  \mu=(4,12,0).
\]
The first two occur in the paths with $h_x=2,1$,
respectively. The last is the class count of $w$.
We have $\sigma(K)=(1,3,0)\le\lambda$, but $\beta$
is interior to the segment and $\beta-\lambda$ is
opposite to $\mu-\lambda$. On the other hand every
path below the original maximum has at most fifteen
folds, hence new degree at most $1515$.
Thus the strict separation~\textup{(5.29)} of~\cite{SeriesII}
holds. By Theorem~\ref{th:rowcut} the surviving
canonical coefficients in the product through $w$,
after division by $H_K$, are integers. In particular
no canonical coefficient with output $x$ can retain
the excess degree $1601$.
\end{example}

\section{All positive weights on a parabolic row in type
\texorpdfstring{$\widetilde C_n$}{affine C}}\label{sec:spherical}

We now fix the prefix $w=w_K$ of Section~\ref{sub:satakeinput}
and allow \emph{any} positive ordered weight $L=(b,a,c)$.
We give the full right partition here, including its
order, the leading products on its intersections with
the inverse cells, and the integral filtrations.
The first step, a calculation in the spherical algebra,
is independent of the affine conjectures P1--P15.
The resulting row formula also recovers the upper bound
of Proposition~\ref{prop:opprow}.

\subsection{The evaluations}\label{sub:evals}

Write $\delta=c-b$, $N=n(n-1)a+nb$. Set
\begin{equation}\label{eq:depth}
 k=\#\{0\le j<n:\delta>2ja\},\qquad r=n-k .
\end{equation}
We call $r$ the depth. For $r\le m\le n$ put $p=n-m$ and set
\begin{equation}\label{eq:evaldegree}
 \delta_m=\delta-2pa,\qquad e_m=m(\delta_m)_+ .
\end{equation}
Here $e_r=0$ even if $r=0$ and $\delta_0>0$.
For $m>r$ we have $\delta_m>0$ and $e_m>e_{m-1}$.
The starting layer of a partition is
\[
                  m(\lambda)=\max(r,\ell_0(\lambda)).
\]
Partitions are padded with zeros. Put
$B_\lambda=C_{d_\lambda}$, and let $\lambda_{[m]}$
be the first $m$ entries. For a partition of layer $m$
write
\begin{equation}\label{eq:charlab}
 X_\lambda=
 \begin{cases}
  1 & m=0,\\
  \chi^C_{\lambda_{[m]}} & m=r>0,\ \delta_r<0,\\
  \chi^B_{\lambda_{[m]}} & m=r>0,\ \delta_r=0,\\
  \chi^C_{\lambda_{[m]}-(1^m)} & m>r .
 \end{cases}
\end{equation}
For each $m$ these run once through all irreducible
characters of the indicated group. Denote the
corresponding integral character ring by $\mathcal R_m$.
Let $\mathbf 0$ denote the zero partition.

For $1\le j\le k$ put $D_j=\delta-2(j-1)a>0$. Define
the algebra maps
\begin{equation}\label{eq:ev}
 \rho_m:\mathcal S_K\longrightarrow\mathcal A_m,\qquad
 F\longmapsto
 (\Psi^{-1}F)(z_1,\ldots,z_m,-v^{-D_1},\ldots,-v^{-D_p}).
\end{equation}
Thus $\rho_n=\Psi^{-1}$. For $s<m$, $\rho_s$ is
obtained from $\rho_m$ by further evaluations, since
the variables are symmetric. All maps respect bar,
since the variables can also be inverted separately.

\begin{lemma}[The leading characters]\label{lem:evlead}
For $F=S_\lambda$ or $B_\lambda$ we have
\[
 \deg \rho_m(F)\le e_m,\qquad
 [v^{e_m}]\rho_m(F)=
 \begin{cases}
     X_\lambda & m=m(\lambda),\\
     0& m\ne m(\lambda).
 \end{cases}
\]
\end{lemma}
\begin{proof}
Use~\eqref{eq:park}--\eqref{eq:parkc}. Compute
degrees in the fraction field of the group ring
over $\Q(z_1,\ldots,z_m)$ by subtracting denominator
degrees. The leading coefficient is the corresponding
quotient. This rule follows from the total order and
also applies when the value group is non-Archimedean.
The denominator $Q_\lambda$ has leading term $1$.

Call the last $p$ entries in~\eqref{eq:ev} fixed.
In a nonzero summand of~\eqref{eq:park} they occur
without inversion, in order $p,p-1,\ldots,1$,
possibly interspersed among the free variables.
Indeed inversion of the first fixed entry is killed
by $1+t/z_i$. If entry $j-1$ is not inverted,
inversion of entry $j$ is killed by the factor
$1-q/(z_i z_l)$ of that pair. An adjacent pair of
labels in the wrong order is killed by $1-q z_l/z_i$
for $i<l$. None of the denominators vanishes since
the $D_j$ are distinct and positive.

At the entry $-v^{-D_j}$ the one-variable factor
has degree $D_1-D_j=2(j-1)a$ and leading coefficient
one. For each pair of fixed entries the two factors
have degrees $0,-2a$ and leading coefficients one,
since the sum of two distinct $D_j$ exceeds $2a$.
The contributions from fixed entries thus have total
degree zero before the monomial is included.

For a free variable $z$, possibly inverted, the
second factors of the pairs with fixed entries give
\[
 \prod_{j=1}^p \frac{1+v^{D_j-2a}/z}{1+v^{D_j}/z}
                =\frac{1+v^{\delta_m}/z}{1+v^\delta/z}.
\]
The first factor of such a pair has leading term one
if $z$ comes first. If the fixed entry comes first,
the degree drops by $\min(2a,D_j)>0$. The free
one-variable factor, including the displayed
quotient, becomes
\[
        \frac{(1-u/z)(1+v^{\delta_m}/z)}{1-z^{-2}} .
\]
The free pairs contribute the ordinary Weyl
denominators in degree zero. The monomial cannot
increase degree. These facts prove the bound, with
equality possible only when all fixed entries come
last and $\ell_0(\lambda)\le m$.

At degree $e_m$ we are left with the character sums
of Section~\ref{sub:satakeinput}. For $\delta_m>0$
we subtract one from every free exponent. When
$m>0$ and $\lambda_m=0$ this sum vanishes. At $m=0$
only $\lambda=\mathbf 0$ contributes. This proves
the assertion for $S_\lambda$. In
$B_\lambda-S_\lambda$ the coefficients of the
$S_\mu$ have negative degree by comparing at
$T_{d_\mu}$, so the same formula holds.
\end{proof}

\subsection{The integral kernels and the full spherical basis}
\label{sub:evkernel}

For $m>r$ put
\[
   F_m=\prod_{i=1}^m(z_i+z_i^{-1}
                          +v^{\delta_m}+v^{-\delta_m}).
\]

\begin{theorem}[Successive Satake evaluations]\label{th:evker}
For every $r\le m\le n$ one has
\begin{align}
 \ker\rho_m&=\bigoplus_{\ell_0(\lambda)>m} A_L B_\lambda,
                                      \label{eq:kerlayer}\\
 \rho_m(B_\lambda)&=
 \begin{cases}
       X_\lambda & m=m(\lambda)=r,\\
       F_m X_\lambda & m=m(\lambda)>r .
 \end{cases}                       \label{eq:fullcharacter}
\end{align}
The elements $\rho_m(B_\lambda)$ with
$\ell_0(\lambda)\le m$ form an $A_L$-basis of
$\mathcal A_m$. For $m>m(\lambda)$,
$\rho_m(B_\lambda)$ is the unique bar invariant lift
of $\rho_{m-1}(B_\lambda)$ of degree less than $e_m$.
Thus the formulas determine $\Psi^{-1}(B_\lambda)$
for every $\lambda$.
\end{theorem}
\begin{proof}
By triangularity in Section~\ref{sub:satakeinput},
$\rho_n(B_\lambda)$ is monic on orbit sums in the
order of $\sum_i(n+1-i)\lambda_i$, with all other
terms strictly smaller. Evaluating a symmetric orbit
sum preserves the leading orbit in the first $m$
variables if $\ell_0(\lambda)\le m$. Indeed the
monomials leaving zeros at the fixed positions give
that orbit exactly once, and dropping any positive
part strictly lowers the measure, retaining the
original coefficients $n+1-i$ on the first $m$
positions. This measure has finite sublevel sets.
This proves the basis assertion.

For $\ell_0(\lambda)>m$, expand
\[
 \rho_m(B_\lambda)=
        \sum_{\ell_0(\mu)\le m} a_\mu\rho_m(B_\mu).
\]
All coefficients are bar invariant. If any survive,
let $M\ge0$ be their largest degree and choose a
label of degree $M$ of layer $s$. Apply the further
evaluation to $\rho_s$, leaving the coefficients
unchanged. By Lemma~\ref{lem:evlead}, at degree
$M+e_s$ the right side gives a nonzero combination
of distinct irreducible characters of layer $s$.
The left side has degree strictly below $e_s$.
This proves~\eqref{eq:kerlayer}. For $m=r$ the
character formula follows at once from bar invariance.

For $m>r$ the evaluation from $m$ to $m-1$ variables
has kernel $F_m\mathcal A_m$. Indeed $\mathcal A_m$
is the ring of symmetric polynomials in
$Y_i=z_i+z_i^{-1}$ over $A_L$, by the recursion for
$z^j+z^{-j}$. Vanishing when the last $Y_i$ is
$-v^{\delta_m}-v^{-\delta_m}$ gives the monic
linear factor in that variable. By symmetry we get
all the factors, successively dividing in the
polynomial domain. The quotient is symmetric.
For $m=m(\lambda)>r$, equation~\eqref{eq:kerlayer}
one step below gives this divisibility.
Since $F_m$ is bar invariant with leading term
$v^{e_m}$, the quotient is bar invariant of degree
at most zero, hence is $X_\lambda$ by the lemma.
For the same reason no nonzero bar invariant kernel
element has degree below $e_m$. This proves the
uniqueness assertion, and existence follows from
the lemma.
\end{proof}

There is a finite way to take the lift in this theorem,
valid over the ordered groups used here. Put
$A_m'=v^{\delta_m}+v^{-\delta_m}$ for $m>r$.
For the elementary symmetric polynomials $\sigma_i$ in
the $Y_j$ lift $\sigma_i$ on $m-1$ variables to
\[
          \sum_{j=0}^i (A_m')^j \sigma_{i-j}
\]
on $m$ variables, where $\sigma_0=1$. This is a right
inverse by substitution at $Y_m=-A_m'$. Expressing
symmetric polynomials in elementary functions works
integrally by subtracting the leading symmetric
monomials. Lift the previous answer in this way.
For a term of highest degree $e_m+d$ with $d\ge0$
and coefficient $U(Y)$ subtract
$U(Y)F_m(v^d+v^{-d})$ for $d>0$, or $U(Y)F_m$ for
$d=0$. All degrees of the initial lift have absolute
value bounded by an integral multiple of $\delta_m$.
Indeed the only parameter exponents used up to this
step are sums and differences of positive $\delta_i$
with $r<i\le m$, by induction. Above the cutoff,
a subtraction introduces terms at least $\delta_m$
below the cancelled term. In the finite number of
successive intervals of width $\delta_m$ each step
thus removes a highest term without creating another
term in that interval. This proves termination, also
if some of the positive parameters are infinitesimal
relative to others.

\begin{example}\label{ex:evlift}
For $n=2$ write $A=v^\delta+v^{-\delta}$ and
$A'=v^{\delta-2a}+v^{2a-\delta}$. Let $D(t)$ be
$v^t+v^{-t}$ for $t>0$, one for $t=0$ and zero for
$t<0$. With $\mathbf 1$ denoting an indicator, the lifts are
\[
\begin{aligned}
 \rho_2(B_{(1,0)})&=Y_1+Y_2+D(\delta)+D(\delta-2a),\\
 \rho_2(B_{(1,1)})&=(Y_1+D(\delta))(Y_2+D(\delta))
                                      +\mathbf 1_{\delta\le0}.
\end{aligned}
\]
For example, if $\delta>2a$, at $Y_2=-A$ the first
lift gives $Y_1+A'$. This vanishes at $Y_1=-A'$.
The degree of that lift is $\delta<2\delta$,
so this is the required lift. At $\delta=2a$ the
remaining rank-one character is $Y_1+1$.
\end{example}

\begin{corollary}[Products in a layer]\label{cor:evprod}
Let $b_{\lambda\mu}^\nu$ be the coefficient of
$B_\nu$ in $B_\lambda\star B_\mu$.
Set $m=\max(m(\lambda),m(\mu))$, with
$m(\lambda)=m$ after interchange if necessary.
There are no terms below layer $m$ in numerical
order. The coefficients on layer $m$ are specified by
\begin{equation}\label{eq:exactchar}
 \sum_{m(\nu)=m} b_{\lambda\mu}^\nu X_\nu
                   = X_\lambda \rho_m(B_\mu) .
\end{equation}
For \emph{every} output of layer $s$ the degree is
at most $e_s$, and the coefficient of $v^{e_s}$ is
zero unless both inputs have layer $s$. For three
labels of layer $s$ that coefficient is the
multiplicity of $X_\nu$ in $X_\lambda X_\mu$.
\end{corollary}
\begin{proof}
The first assertion follows from~\eqref{eq:kerlayer}
at $m-1$ when $m>r$. Apply $\rho_m$ and cancel the
common factor in~\eqref{eq:fullcharacter} to obtain
\eqref{eq:exactchar}. The leading assertion there
follows by Lemma~\ref{lem:evlead}.
For $s>m$ proceed by increasing $s$. Under $\rho_s$
the product has degree strictly less than $2e_s$.
Outputs above $s$ vanish and those below $s$ give
degree strictly less than $2e_s$ by induction.
On layer $s$ a largest coefficient degree at least
$e_s$ would survive after multiplication by the
common leading power $v^{e_s}$, by independence of
the characters. This proves the strict bound.
\end{proof}

For $\delta<0$ the entire product is the character
product of \cite[Theorem~6.2 and Corollary~6.3]{Knop}.
The special-parameter inequality in that theorem
selects this end of the diagram. With the parameter
convention of \cite[(4.14)]{Knop} the dual type
here is $C$. At $\delta=0$ the two end parameters
agree, the long simple root ceases to be special,
and the same theorem gives the usual dual type $B$.
When $\delta>0$ several different groups occur in
the same spherical algebra. Only the first layer
has its character product as the full product in
its quotient. On the other layers the exact
product in the corresponding successive quotient
includes $F_m$ by~\eqref{eq:exactchar}.

\begin{example}\label{ex:evprod}
Keep $n=2$ and take $0<\delta<2a$. Set
$A=v^\delta+v^{-\delta}$, $\alpha=(1,1)$,
$\beta=(1,0)$. Then
\[
 B_\alpha\star B_\alpha
  =B_{(2,2)}+A B_{(2,1)}+(A^2-1)B_\alpha,\qquad
 B_\beta\star B_\alpha=B_{(2,1)}+A B_\alpha .
\]
Indeed the three type $C_2$ characters are
$Y_1Y_2+1$, $Y_1+Y_2$, and $1$.
The second product has degree below $2\delta$
in every coordinate. In the first layer the square
of $B_\beta$ is $B_{(2,0)}+B_{\mathbf 0}$ modulo
$\ker\rho_1$, by the rank-one character identity.
\end{example}

\subsection{A chain of right cells}\label{sub:parabolicchain}

Return to the original $x$ coordinates of
Section~\ref{sub:supportinput}. Put
\[
 \mathcal P=\{x\in W:x=w\cdot q\text{ for some }q\}.
\]
It is the set of alcoves $x\mathfrak a$ on which
$1/2<x_1<\cdots<x_n$. Indeed these inequalities
are exactly the separation of the alcove from
$\mathfrak a$ by all $K$-walls, the left descent
test for the prefix $w$. Since the signed permutation
part sends each coordinate into $(-1/2,1/2)$, all
translation coordinates in Section~\ref{sub:supportinput}
are positive integers on this row.
For $x\in\mathcal P$ set
\[
              l(x)=\#\{i:x_i>1\text{ on }x\mathfrak a\}.
\]
This count is constant on the part of a right
$W_K$-coset in $\mathcal P$. All its alcoves lie in
the same open unit cube centred at the image of
$p_K=(1/2,\ldots,1/2)$, with half-integral centre
coordinates. For $0\le s\le n$ write $j=n-s$ and
put
\begin{equation}\label{eq:Gpref}
 M_s=K\cap P_j,\qquad
 G_s=w w_{M_s} v_j=w\sigma_{[j+1,n]}h_{j+1}
\end{equation}
in the notation of Sections~\ref{sub:affstep}
and~\ref{sub:tiedends}, with empty factors equal to
the identity. Thus $G_0=w$, $G_n=g$ and $G_{n-1}=z$
of~\eqref{eq:opprow}. Cancelling the common
parabolic longest element gives reduced prefix
$w$ and reduced suffix $v_j$, by shortest
representatives in the two parabolics.

\begin{lemma}[Nested prefixes]\label{lem:prefixcube}
For $x\in\mathcal P$ we have
\[
      x=G_s\cdot q'\text{ for some }q'
                   \quad\Longleftrightarrow\quad l(x)\ge s .
\]
The longest element of $xW_K$ is a $d_\lambda$ with
$\ell_0(\lambda)=l(x)$.
\end{lemma}
\begin{proof}
The image of $(u_1,\ldots,u_n)\in\mathfrak a$
under $G_s$ is
\[
  (1-u_1,\ldots,1-u_j,1+u_n,\ldots,1+u_{j+1}).
\]
For its separating hyperplanes, all coordinates
cross $1/2$ and the last $s$ also cross $1$.
All differences with indices in increasing order
cross zero, all pair sums cross one, and the sums
within the last $s$ also cross two. These are all
the crossings, since each mixed sum is less than
two and all differences have absolute value below
one. Containment of this list in the separating
hyperplanes for $x$ is exactly the indicated
inequality. It is the prefix criterion since the
size of the symmetric difference counts the distance
between the two alcoves.

Completion on the right to the longest element
of $xW_K$ preserves the prefix $w$ and gives
suffix $w$. Hence the result is the longest in a
double coset, necessarily $d_\lambda$. In the
original coordinates it acts by
$u_i\mapsto 1+\lambda_{n+1-i}-u_i$. Use constancy
of the count on the cube.
\end{proof}

\begin{theorem}[The whole parabolic row]\label{th:parchain}
Under the affine cell-theoretic input
{\rm(H1)--(H3)} of Sections~\ref{sub:properties}
and~\ref{sub:affinput}, at every positive ordered
weight the right cells in $\mathcal P$ are precisely
\begin{equation}\label{eq:parchain}
 \mathcal P_r=\{x\in\mathcal P:l(x)\le r\},\qquad
 \mathcal P_m=\{x\in\mathcal P:l(x)=m\}\quad(r<m\le n).
\end{equation}
They form a strict chain, larger $m$ being lower,
and they are the nonempty intersections of
$\mathcal P$ with the two-sided cells. For $x$ in
the row of index $m$,
\begin{equation}\label{eq:chainvalue}
           \ba_L(x)=N+e_m=\max(N,N_{n-l(x)}).
\end{equation}
The shortest elements are $w$ for $m=r$ and $G_m$
for $m>r$. Invert for the left cells.

The intersection $\mathcal P_m\cap\mathcal P_m^{-1}$
has leading ring $\mathcal R_m$ as a based ring
with involution. The isomorphism sends
$t_{d_\lambda}$ to $X_\lambda$ for $m(\lambda)=m$.
The distinguished element is $d_{\mathbf 0}$
for $m=r$ and $d_{(1^m)}$ otherwise, with sign one.
\end{theorem}
\begin{proof}
The external input in this proof is {\rm(H1)--(H3)}
at the weight in question. As recalled in
Section~\ref{sub:affinput}, we take the assertion at all positive integral
weights of the given affine system from Tang's preprint \cite[Theorem~1.1]{TangAff},
and use the ordered-weight extension
\cite[Theorem~3.1]{SeriesII}. In particular the ambient
$\ba$-maxima exist, the equal-value comparison in
{\rm(H1)} is available, and the selectors in
{\rm(H3)} refer to the ambient leading ring.
The finite parabolic generation statement of
Section~\ref{sub:affinput} is unnecessary here,
as is {\rm(H4)}.

First compute the ambient value at $d_\lambda$.
Multiplication of two $B$'s in the ordinary algebra
adds $N$ to each nonzero coefficient degree of
Corollary~\ref{cor:evprod}, since $H_K$ is monic
of degree $N$. Thus the maximum degree at
$d_\lambda$ restricted to products of two such inputs
is $N+e_{m(\lambda)}$. It is attained by taking
$B_\lambda$ and the $B$-label of the trivial character
in layer $m(\lambda)$, since the corresponding
character multiplicity is one.

It remains to compare with the maximum over
\emph{all} ambient inputs. Let $d$ be the distinguished
element of the left $L$-cell of $d_\lambda$. By
{\rm(H3)}, $t_{d_\lambda}(n_dt_d)=t_{d_\lambda}$.
Consequently the coefficient of $C_{d_\lambda}$ in
$C_{d_\lambda}C_d$ at degree $\ba_L(d_\lambda)$
is $n_d$, in particular nonzero. Every generator of
$K$ is a right descent of $d_\lambda$, and hence of
$d$ by right-descent invariance of the left cell.
Since $d=d^{-1}$, each is also a left descent of
$d$. Thus $d$ is the longest element of its
$W_K$ double coset and equals $d_\mu$ for some
$\mu$. The ambient maximum is therefore attained by
a product of two $B$-indices. The restricted and
ambient maxima coincide, giving
$\ba_L(d_\lambda)=N+e_{m(\lambda)}$.

For $x\in\mathcal P$ take $s=l(x)$.
The reduced factors $w,v_{n-s}$ of $G_s$ give
the lower bound $\max(N,N_{n-s})$ for $\ba_L(x)$:
their canonical squares have leading coefficient
of degree $N$, respectively $N_{n-s}$, at their
own indices, and {\rm(H1)} applies to the corresponding
reduced-factor comparisons. For the upper bound,
complete $x$ on the right by Lemma~\ref{lem:prefixcube}.
The resulting $d_\lambda$ has $\ell_0(\lambda)=s$
and satisfies $d_\lambda\le_R^L x$. Thus
{\rm(H1)} and the ambient value already established
at $d_\lambda$ give $\ba_L(x)\le N+e_{\max(r,s)}$.
The bounds agree by~\eqref{eq:topvalues}, since
\[
                 N_{n-s}-N=s(\delta-2(n-s)a).
\]
Every element in the first set of~\eqref{eq:parchain}
has prefix $w$ of the same value. In each subsequent
set it has prefix $G_m$ of the same value. Thus
{\rm(H1)} gives right equivalence to that common
prefix. The intersections are entire right cells
by constancy of left descents. Strict increase of
the values separates the two-sided cells, and
the prefixes are nested. This proves the partition
and order assertions.

The intersection with the inverse consists exactly
of the $d_\lambda$ in that layer. By {\rm(H2)} this intersection is closed under the
ambient leading product, so the computation in
Corollary~\ref{cor:evprod}, together with the ambient
degree just proved, gives exactly the stated based
product. Inversion fixes all these elements.
The selector furnished by {\rm(H3)} for the inverse
left cell acts as the identity on the corner on
both sides, hence is its unit. The unit of
$\mathcal R_m$ is the trivial irreducible character,
whose label is $\mathbf 0$ if $m=r$, and $(1^m)$
otherwise. Since the selector is a signed basis
element and the character-ring unit is a positive
basis element, its sign is one.
\end{proof}

We can now recover the upper bound of
Proposition~\ref{prop:opprow} without the finite parabolic
generation assumption. Take $c>b>0$ and $x\in\mathcal P$
outside $\Omega(h)$. If $l(x)=n$, Lemma~\ref{lem:prefixcube}
gives the prefix $G_n=w\omega h$, which puts $x$ in
$\Omega(h)$. Hence $l(x)<n$. By~\eqref{eq:chainvalue},
\[
          \ba_L(x)=\max(N,N_{n-l(x)})\le\max(N,N_1),
\]
since $j(n-j)\ge n-1$ for $1\le j<n$. The common
witness is $G_{n-1}=z$.

\begin{example}\label{ex:chain4}
Take $n=4$, $a=2$, $b=3$, so $N=36$.
For $0\le s\le4$, the prefix $G_s$ of~\eqref{eq:Gpref}
has value $36+s(c+4s-19)_+$. The first row
of~\eqref{eq:parchain} has index
$r=\#\{0\le j<4:c\le 3+4j\}$. For $r>0$ the group in
\eqref{eq:charlab} is $\mathrm{SO}_{2r+1}$ at
$c=19-4r$ and $\mathrm{Sp}_{2r}$ otherwise.
For $r=0$ it is trivial.
At $c=7$ the right partition here is the same
as at $c=6$, but the leading products on the first
intersection have changed. In type $B_3$ the
product of the characters of weights $(1,0,0)$
and $(1,1,1)$ contains $(1,1,1)$ once. In type
$C_3$ it does not contain it. Indeed multiply the
alternating Weyl numerator for $(1,1,1)$ by the
character of the vector representation. Its weights
are the signed coordinate vectors, and also zero
in type $B_3$. Only zero preserves the norm of the
shifted highest weight, since each of its coordinates
is at least $3/2$.
\end{example}

\begin{corollary}[Necessary hyperplanes]\label{cor:evwalls}
For $0\le j<n$ one has the sharp comparison
\begin{equation}\label{eq:evwalls}
     w\sim_R^L G_{n-j}\quad\Longleftrightarrow\quad
     w\sim_{LR}^L G_{n-j}\quad\Longleftrightarrow\quad
                           c-b\le 2ja .
\end{equation}
The positive hyperplanes $c-b=2ja$ are precisely
those needed for the right and two-sided partitions
restricted to $\mathcal P$. The right partition here
is generated by its restrictions from incident
chambers, and so is the two-sided partition restricted
to $\mathcal P$. The dual statements hold on
$\mathcal P^{-1}$.

For any one of the three partitions on the whole
group every finite arrangement giving constancy on
facets must include
\[
 c-b=ia,\qquad
 i\in\{0,2,\ldots,2n-2\}\ \cup\ \{n-1,n,\ldots,2n-2\}
\]
and all images under independent changes of signs
and interchange of the ends. In particular the number
of necessary hyperplanes in the full signed space is
at least
\[
                      8n+1+4\left\lfloor\frac{n-2}{2}\right\rfloor.
\]
\end{corollary}
\begin{proof}
Use~\eqref{eq:parchain} and the definition of $r$.
A change occurs at every positive point of each
indicated even wall, forcing that hyperplane by
finiteness. On a wall the smaller-$\delta$ side
has the wall partition, while the other side
refines it. This proves generation even in a
further finite subdivision, by taking a generic
direction on the former side. Use inversion, diagram
symmetry, the sign rule and
\cite[Corollary~5.9 and Theorem~5.11]{ZAffine} for
the remaining assertions. The earlier $8n+1$ include
the coordinates, $b=\pm c$, the finite parabolic
walls and all signed images of $c-b=ia$ for
$n-1\le i\le2n-2$. Each positive even $i<n-1$
adds four distinct hyperplanes.
\end{proof}

\subsection{The integral filtration of the induced module}
\label{sub:chainmodules}

Let $P^L=C_w^L\HH_L$. Keep $R$ and the translation
action of~\eqref{eq:endsupport} in the original
coordinates. In $R$ put
\[
 D_s=\left(\prod_{i\in A}(1+t_i):A\subseteq\{1,\ldots,n\},
                                      \ |A|=s\right)
       \quad(0\le s\le n),\qquad D_{n+1}=0.
\]
In particular $D_0=R$. Write $P_s^L=C_{G_s}^L\HH_L$
and $P_{n+1}^L=0$.

For nonsplit wall filtrations in finite types $A_1$ and
$B_2$ see \cite[Examples~5.3--5.4]{ZS}. In the present
case, after augmentation the obstruction to splitting
is already visible on the translation subgroup and
persists over every field.

\begin{theorem}[Integral sections on every wall]\label{th:chainmod}
The inclusions
\[
       0=P_{n+1}^L\subset P_n^L\subset\cdots
                 \subset P_1^L\subset P_0^L=P^L
\]
come from a single filtration over the Laurent
coefficient ring in the three independent parameters.
Its inclusions split as maps of modules over that
coefficient ring, upon forgetting the Hecke action.
At each positive weight, using {\rm(H1)--(H3)}
as in Theorem~\ref{th:parchain}, the cell modules
of~\eqref{eq:parchain} are
\begin{equation}\label{eq:chainmod}
       P^L/P_{r+1}^L,\qquad
       P_m^L/P_{m+1}^L\quad (r<m\le n)
\end{equation}
in order of increasing value. At the wall
$\delta=2(n-r)a$, $1\le r\le n$, the first module
has the two sections from the side
$\delta>2(n-r)a$ via the exact sequence
\begin{equation}\label{eq:chainext}
 0\longrightarrow P_r^L/P_{r+1}^L
 \longrightarrow P^L/P_{r+1}^L
 \longrightarrow P^L/P_r^L\longrightarrow0 .
\end{equation}
Here the side means the adjacent region with first
row of index $r-1$. The sections are obtained by
evaluating the common Laurent subquotients at the
wall. The other subquotients keep their indices.

After augmentation the entire filtration on
translations is $D_s\subset R$. Over $\Z$ and over
every field, the sequence
\[
 0\longrightarrow D_r/D_{r+1}\longrightarrow R/D_{r+1}
       \longrightarrow R/D_r\longrightarrow0
\]
does not split over the translation ring.
\end{theorem}
\begin{proof}
The following parabolic identity holds for all
positive weights with $j=n-s$.
\begin{equation}\label{eq:chainmap}
 C_{G_s}^L=\frac{C_w^L C_{v_j}^L}{H_{M_s}}
  =\sum_{\substack{q\in W_{P_j}\\ q^{-1}\in W^{M_s}}}
        v^{L(q)-L(w_{M_s}v_j)} C_w^L T_q .
\end{equation}
Here $H_{M_s}=h_{w_{M_s},w_{M_s},w_{M_s}}$.
As in~\eqref{eq:endmap}, expand the parabolic
longest element over the shortest left coset
representatives. They are shortest also for
$W_K$ on the left. The largest possible $L(q)$ is
$L(v_j)-L(w_{M_s})$ because $w_{M_s}q$ adds lengths
and belongs to $W_{P_j}$. Equality requires
$w_{M_s}q=v_j$ by strict positivity. Thus this
bar invariant expression is triangular with leading
index $G_s$, proving the identity.

If $s>r$, the union of rows of indices at least
$s$ is right lower by Theorem~\ref{th:parchain}
and the right ideal property of $P^L$. Its
canonical span equals $P_s^L$. Indeed each of
its indices is $G_s\cdot q'$ by
Lemma~\ref{lem:prefixcube}. The elements
$C_{G_s}^L T_{q'}$ are triangular with these
leading indices, and lie in the span. Induction
on length proves equality. This proves the
module assertion for all the cuts needed at $L$.

For the common filtration, choose an injective
positive ordered weight $L_{\mathrm{gen}}$ on the
lattice of the three independent parameters with
$\delta>2(n-1)a$. Write
$\mathscr A=\Z[\Lambda]$ for its Laurent coefficient
ring and $\mathscr H$ for the Hecke algebra over
$\mathscr A$. Write
$\mathscr P_s=C_{G_s}^{L_{\mathrm{gen}}}\mathscr H$
for $0\le s\le n$, with $\mathscr P_{n+1}=0$.
Here $r=0$, so all the cuts are the canonical
coordinate spans of the nested sets $l(x)\ge s$
by the preceding paragraph. An
$\mathscr A$-module complement at each cut is
the span of the remaining canonical basis vectors.
In particular the inclusions and their quotients
split over the coefficient ring. Splitting as right
$\mathscr H$-modules is a separate question.

For an arbitrary positive ordered weight $L$ the
parameter map $\mathscr A\to A_L$ gives
$A_L\otimes_{\mathscr A}\mathscr H\simeq\HH_L$.
The corresponding identification of
$A_L\otimes_{\mathscr A}\mathscr P_0$ with $P^L$
can also be seen on the basis
$C_wT_q$ for $q$ running through the shortest representatives
of the cosets $W_Kq$.
Indeed the parabolic longest-element formula has
leading coefficient one at $T_w$, and the products
with these $T_q$ have disjoint standard coset supports.
For every $s$, formula~\eqref{eq:chainmap} is already an
expression with Laurent coefficients, with the same
finite set of coset indices at every positive weight.
Consequently it specializes $C_{G_s}^{L_{\mathrm{gen}}}$
to exactly $C_{G_s}^L$. The inclusion of
$\mathscr P_s$ in $\mathscr P_0$, and the inclusions
between successive cuts, remain injective after this
base change because they are split on the coefficient
lattices. Their images are precisely the ideals
$C_{G_s}^L\HH_L$.

This proves the claimed filtration, including cuts
not required by the partition at $L$. More generally the chosen coefficient splittings
preserve exactness under arbitrary base change,
including nonflat maps. We need not identify the specialized
generic canonical basis with the canonical basis at
$L$. For the cuts with $s>r$ the latter description
was proved directly above. At the wall the first
module is precisely the extension~\eqref{eq:chainext},
and its two subquotients are the evaluations of the
common Laurent subquotients for the adjacent region.
The splitting on coefficient lattices does not imply
splitting of this extension as a Hecke-module
extension.

Use the vertex realization at the end of the
proof of Theorem~\ref{th:endsplit}. In
\eqref{eq:chainmap} the stabilizer of $p_K$
inside $W_{P_j}$ is $W_{M_s}$. The orbit changes
signs independently on the last $s$ entries of
$p_K$. Thus the generator becomes
$\prod_{i=j+1}^n(1+t_i)$. Permutations give
all the indicated subsets and sign changes
replace factors by unit multiples. This proves
the formula for the full submodule.

For nonsplitting, let $B=\Z$ or any field, and use
$R_B=B[t_1^{\pm1},\ldots,t_n^{\pm1}]$ and
the ideals $D_sR_B$ (denoted here again by $D_s$).
The exact sequence under consideration is obtained
by the augmentation of the coefficient parameters
followed by extension of scalars to $B$.
Exactness follows from the coefficient-lattice
splittings above. There is an equality of ideals
\begin{equation}\label{eq:boolean}
 D_{r+1}=\bigcap_{|A|=r} (1+t_i:i\notin A).
\end{equation}
In the polynomial variables $u_i=1+t_i$ the
right-hand intersection consists of the monomials
whose supports meet every complement of an $r$-set,
or equivalently whose supports have size at least
$r+1$. These are exactly the monomials divisible
by one of the squarefree generators of $D_{r+1}$.
Localizing at the finitely many $t_i=u_i-1$
preserves the finite intersection, proving the
identity also in $R_B$ (including $r=n$).

Each quotient on the right is the Laurent polynomial
ring in the variables $t_i$ with $i\in A$ over $B$,
and hence a domain. By~\eqref{eq:boolean},
$R_B/D_{r+1}$ embeds into the product of these
quotients. Any idempotent has image zero or one
in each factor. All those images coincide upon
further evaluation at $t_i=-1$ for every $i$.
Thus the middle ring has only the two trivial
idempotents. Both outer modules of the proposed
extension are nonzero: evaluation at $t_i=-1$
gives a nonzero quotient of $R_B/D_r$, whereas
$\prod_{i\in A}(1+t_i)$ for an $r$-set $A$
is nonzero modulo $(1+t_i:i\notin A)$, and
therefore modulo $D_{r+1}$. Finally the endomorphism
ring of the cyclic $R_B$-module $R_B/D_{r+1}$
is $R_B/D_{r+1}$ itself. A splitting as
$R_B$-modules would induce a nontrivial idempotent
there, a contradiction. This proves nonsplitting
over the translation ring and hence also for the
full augmented group action, without contradicting
the earlier coefficient-lattice splitting.
\end{proof}

\begin{example}\label{ex:chainext}
For $n=3$ on $c-b=2a$ one has $r=2$. Write
$u_i=1+t_i$. The module $R/(u_1u_2u_3)$
contains the submodule generated by
$u_1u_2,u_1u_3,u_2u_3$. Its quotient is supported
on the union of the three coordinate lines in
the $u_i$, including their common point. For
$c-b=4a$ the next quotient is the single copy
of $\Z$ at that point. The same descriptions
work in characteristic two, where $t_i=-1$
means $t_i=1$.
\end{example}

\subsection{The leading ring just beyond equal ends}
\label{sub:nextmatrix}

In the region $0<c-b<2a$, retain the notation $U,I$
of Section~\ref{sub:tiedends}. The based matrix
description of the lowest cell of an extended
affine Weyl group in \cite[Theorem~5.3 and Corollary~5.4]{XieAff}
provides a comparison. Here the cell in question
covers the lowest one in the two-sided order,
by Theorem~\ref{th:endwall}. In root rank two
compare \cite[\S\S2 and 6]{GPC}.

There are close precedents at equal parameters.
For the second lowest cell, Xie and Zhou
\cite[Theorems~1.1 and 1.3]{XZSecond} obtain the
half-order count and the extended cell ring.
In extended type $\widetilde B_n$, Parkinson
\cite[Theorems~1.4 and 1.6]{ParkSecond} gives
the factorization and an explicit matrix description
over the character ring of
$\mathrm{Sp}_{2n-2}\times\Z/2\Z$.
Xie \cite[Theorem~C]{XieBased} characterizes the
equal-parameter affine cell rings admitting a full
matrix presentation. We work in the Coxeter group
of type $\widetilde C_n$ with distinct end weights.
Here the rank $n-1$ character ring comes from
a single step of~\eqref{eq:ev}.

\begin{corollary}[A matrix ring above the lowest cell]\label{cor:nextmatrix}
For $0<c-b<2a$ put $d=2^{n-1}n!$. Then the leading
ring on $U$ is, as a based ring with involution,
\[
        J_U\simeq\Mat_d\bigl(\operatorname{Rep}
                                (\mathrm{Sp}_{2n-2})\bigr)
\]
with transpose on the matrices. Every distinguished
sign here is positive.
\end{corollary}
\begin{proof}
By Theorems~\ref{th:endwall} and~\ref{th:endsplit}
there are $d$ rows $D_y$ with $y=pw$ minimal at
tied ends. The row $D_w$ is $\mathcal P_{n-1}$
by~\eqref{eq:parchain} and the common values.
Let $f_y$ be the selector acting on the left for
$D_y$. Left multiplication by $t_y$ carries
the basis of $D_w$ bijectively onto that of $D_y$
by~\eqref{eq:endoisometry} and its proof, and kills
the other rows by {\rm(H2)}. Its adjoint is left
multiplication by $t_y^*$ by {\rm(H3)}, so
\[
 t_y^* t_{y'}=\delta_{y,y'} f_w,\qquad t_y t_y^*=f_y .
\]
These are identities of elements since the sum of
the selectors is an identity on $U$. The based
isomorphism from the matrix ring sends the entry
$X_\lambda$ in position $(y,y')$ to
$t_y t_{d_\lambda}t_{y'}^*$, for $m(\lambda)=n-1$.
Indeed the middle corner is the one calculated in
Theorem~\ref{th:parchain}, and the two outside
multiplications are basis bijections on the respective
rows and columns. They preserve the other index by
{\rm(H2)}. In particular the diagonal units are
basis elements, giving the sign assertion.
\end{proof}

\subsection{A finite test for the whole spherical basis}
\label{sub:spharr}

How does the change of basis itself compare with
the changes of partition in Corollary~\ref{cor:evwalls}?
There are infinitely many spherical basis elements,
and the lengths of their labels as words are unbounded.
We give a simultaneous bound for the parameter
comparisons in all their coefficients.

A Laurent formula here is an element of the symmetric
polynomial ring in $Y_i=z_i+z_i^{-1}$ with coefficients
in $\Z[v^{\pm a},v^{\pm b},v^{\pm c}]$, the exponents
being independent symbols before evaluation.
A finite arrangement \emph{gives formulas} if
on each facet in the positive cone there is, for
each $\lambda$, a single Laurent formula for
$\rho_n(B_\lambda)$, valid at all ordered weights
of that facet. It is equivalent to ask for such
formulas in the standard Hecke basis. Indeed the
transition between $S_\lambda$ and symmetric orbit
sums is unitriangular with Laurent coefficients
before choosing the order, by
Section~\ref{sub:satakeinput}. This is stronger
information than constancy of the partitions on
$\mathcal P$.

Put $Y_{\widehat i}=(Y_1,\ldots,Y_{i-1},Y_{i+1},
\ldots,Y_m)$ when there are $m$ variables, and write
$D_i(Y)=\prod_{j\ne i}(Y_j-Y_i)$. In this subsection
$D_i(Y)$ always denotes this polynomial.
Put $Q_0(Y)=1$, $Q_1(Y)=-Y$ and
$Q_j(Y)=-YQ_{j-1}(Y)-Q_{j-2}(Y)$ for $j\ge2$,
using $Q$ with an integer subscript for these
polynomials. For a Laurent polynomial $T$ in the
weight group use $T_{\ge0},T_{>0}$ for the indicated
parts in the given order.

\begin{lemma}[A bounded lift]\label{lem:laglift}
Suppose $m>r$ and $G$ is a bar invariant element
of $\mathcal A_{m-1}$ of degree at most $e_{m-1}$.
Put $A=v^{\delta_m}+v^{-\delta_m}$. Define
\begin{align}
 R_m(G)&=\sum_{i=1}^m
     \frac{G(Y_{\widehat i})}{D_i(Y)}
                    \prod_{j\ne i}(Y_j+A),\label{eq:laglift}\\
 T_m(G)&=\sum_{i=1}^m \frac{G(Y_{\widehat i})}{D_i(Y)}
       \sum_{t=1}^{m-2} Q_{t-1}(Y_i)v^{-t\delta_m}.
                                      \label{eq:lagpart}
\end{align}
The sum over $t$ is empty for $m\le2$.
The bar invariant lift of degree less than $e_m$
is
\begin{equation}\label{eq:lagfinal}
        R_m(G)-F_m\left(T_m(G)_{\ge0}
                   +\overline{T_m(G)_{>0}}\right).
\end{equation}
\end{lemma}
\begin{proof}
Temporarily treat $A$ as a new indeterminate.
Lift $G$ by elementary symmetric functions as
after Theorem~\ref{th:evker}, then divide in $A$
by the monic polynomial $\prod_j(Y_j+A)$ and
keep the remainder. At $A=-Y_i$ it has value
$G(Y_{\widehat i})$. Interpolation in $A$ gives
\eqref{eq:laglift}, in particular proving
integrality. Divide by $\prod_j(Y_j+A)$ and put
$A=W+W^{-1}$ with an independent variable $W$.
In the expansion at infinity each summand uses
\[
     (W+Y_i+W^{-1})^{-1}
                  =\sum_{t\ge1} Q_{t-1}(Y_i)W^{-t}.
\]
The coefficients in the sum over $i$ are integral
symmetric polynomials, by the original monic
division and expansion. The finite part in
\eqref{eq:lagpart} suffices after setting
$W=v^{\delta_m}$. Indeed for $m\ge2$ the omitted
rational remainder has degree at most
$e_{m-1}-(m-1)\delta_m<0$. For $m=1$ the bound
is $-\delta_1$. These estimates also follow by
multiplying the finite geometric expansion by
its denominator, so no convergence in the ordered
group is required. Thus~\eqref{eq:lagfinal}
divided by $F_m$ has strictly negative degree.
The correction is bar invariant and vanishes on
evaluation. Apply uniqueness in Theorem~\ref{th:evker}.
\end{proof}

\begin{theorem}[Uniform spherical comparisons]\label{th:sphfinite}
For fixed $n$ a finite arrangement gives formulas
for the whole spherical basis. It suffices to take
the nonzero forms
\begin{equation}\label{eq:sphforms}
    \sum_{i=1}^n h_i\big(\delta-2(n-i)a\big),
          \qquad h_i\in\Z,\qquad
                     \sum_i|h_i|\le(n-1)^2 .
\end{equation}
The least such arrangement in the positive cone
is determined by the finitely many labels
\[
                 \lambda_1\le n-1.
\]
In fact retain precisely those hyperplanes
where the Laurent formulas for one of these labels
differ in the two neighbouring open regions. At a change
of depth from $r$ to $r-1$, every label with
$0<\ell_0(\lambda)\le r$ detects the wall.
At a candidate wall with unchanged depth $r$, it suffices
to test the labels of width at most $\min(n-1,n-r)$.
\end{theorem}
\begin{proof}
Use~\eqref{eq:fullcharacter} at the initial layer
and Lemma~\ref{lem:laglift} thereafter. A monomial
at stage $m$ has exponent a sum of at most
$m(m-1)+1$ signed terms $\delta_i$, $r<i\le m$.
This is clear at the initial layer from $F_m$,
and a lift at $m\ge2$ adds at most $2m-2$ terms,
including the correction. At $m=1$ the lift from
zero is constant. The comparisons for a lift use
at most
\[
           (m-1)(m-2)+1+(m-2)=(m-1)^2
\]
terms at $m\ge2$. The signs of the individual
$\delta_i$ also suffice for the initial decisions,
including the character type. Thus the recipe
gives a common Laurent polynomial on each facet,
taking the indicated parts term by term even when
powers coincide after evaluation. Indeed the tests
are additive on Laurent coefficients, so cancellation
at a common exponent is compatible with truncation.

First consider two open regions with the same
$r$ and a fixed starting layer $s$. As the
partition varies in this layer, the final map on
its initial character $P$ has the form
\begin{equation}\label{eq:sphkernel}
             P\longmapsto
         \sum_{\substack{I\subseteq\{1,\ldots,n\}\\|I|=s}}
                        K_I(Y)P(Y_I)
\end{equation}
over the rational function field in the $Y_i$
and the weight variables. The coefficients are
Laurent in the latter. This follows by induction
from~\eqref{eq:laglift}--\eqref{eq:lagfinal},
since the truncations and bar act only on the
weight coefficients. For $s\ge2$, equality of these maps on the characters
with first part at most $n-s$ suffices. Indeed they
span all symmetric polynomials of degree at most
$n-s$ in each variable, by triangularity on signed
orbit sums. Fix an $s$-subset $J$. In the difference
of the two expressions~\eqref{eq:sphkernel} extend
these character identities linearly over the rational
function field and use the test polynomial
\[
       P_J(T_1,\ldots,T_s)=
                 \prod_{i=1}^s\prod_{j\notin J}(T_i-Y_j).
\]
This extension is made after the weight truncations.
At $T=Y_I$ the result vanishes unless $I=J$, when
it is nonzero. This identifies each coefficient.
By~\eqref{eq:charlab} the tested labels have first
part at most $n-s+1\le n-1$.

For $s=0$ there is only the constant character, and
its lift remains $1$ at every stage by uniqueness.
For $s=1$ there is no dependence on the open region
once $r\in\{0,1\}$ is fixed. Indeed, put
$A_j=v^{\delta_j}+v^{-\delta_j}$. At each stage
$m\ge1$ the answer is
\[
       \sum_{i=1}^m
       \frac{P(Y_i)\prod_{j=r+1}^m(Y_i+A_j)}
            {\prod_{h\ne i}(Y_i-Y_h)} .
\]
This is integral by alternation after clearing the
Vandermonde determinant. It gives~\eqref{eq:fullcharacter}
at $m=1$. For $m>1$, setting $Y_m=-A_m$ recovers
the preceding stage. The expression is bar invariant
of degree at most $\sum_{j=r+1}^m\delta_j<m\delta_m$,
so uniqueness in Theorem~\ref{th:evker} applies.

At a change from $r$ to $r-1$, take
$0<\ell_0(\lambda)\le r$ and evaluate both open
formulas at rank $r$ using the same fixed entries.
The lower-$\delta$ side gives $\chi^C_{\lambda_{[r]}}$.
On the other side, if $\ell_0(\lambda)=r$ the answer is
$F_r\chi^C_{\lambda_{[r]}-(1^r)}$ by~\eqref{eq:fullcharacter}.
It depends on $A_r=v^{\delta_r}+v^{-\delta_r}$.
If $\ell_0(\lambda)<r$, the new initial layer is $r-1$
with the nonconstant character $P=\chi^C_{\lambda_{[r-1]}}$.
All terms in $T_r(P)$ have negative degree, so the answer
at rank $r$ is $R_r(P)$. As a polynomial in $A_r$ it takes
the values $P(Y_{\widehat i})$ at $A_r=-Y_i$. These are
not all equal, since equality would give a polynomial
independent of each of the $r$ variables and force $P$
to be constant. Thus in both cases the two Laurent formulas
differ. In particular the label $(1,0,\ldots,0)$ detects
every change of depth.

On the two sides of a candidate hyperplane with
unchanged depth $r$, the formulas
agree for all labels if and only if the two
coefficients $K_{\{1,\ldots,s\}}$ in
\eqref{eq:sphkernel} agree for every
$\max(2,r)\le s<n$. Indeed the output is symmetric in the $Y_i$, so
uniqueness in subset interpolation gives
$K_{\pi I}=\pi K_I$ for every permutation $\pi$.
At $s=n$ the
initial character rule already gives the same formula.
Equivalently it is enough here to test the labels
with
\[
              \lambda_1\le\min(n-1,n-r).
\]
For $s=r\ge2$ the character label needs no shift,
so the bound for that layer is $n-s$. For
$s>r$, $s\ge2$, it is $n-s+1$.

Finally two different Laurent formulas on open
regions cannot be given by one formula there,
since each region contains weights with independent
parameters. If the two formulas agree, expand their
common answer in the $S$-basis before evaluation.
At real weights with rationally independent parameters
distinct Laurent monomials cannot cancel. Hence each
exponent in a lower coefficient is strictly negative
there. By density its linear form is nonpositive on
both regions and their common open face. A nonzero
linear form cannot have a local maximum at an interior
point of this union, so the inequality is strict
throughout. Finite sign realization
\cite[Lemma~2.1]{SeriesII} gives the same conclusion
for ordered weights. The bar condition holds identically. Uniqueness
of the canonical element gives the same answer
on the wall. All the nonempty walls in
\eqref{eq:sphforms} have the form $\delta=qa$
for rational $q$, with no intersections at $a>0$
unless they coincide. Thus this removal procedure
is exact. A hyperplane where the open formulas
differ must itself be present in any finite
arrangement giving formulas, by considering a
generic point of that hyperplane.
\end{proof}

\begin{theorem}[Additional walls in the spherical basis]\label{th:sphmore}
For the spherical basis elements with $\ell_0(\lambda)=n-1$,
the least arrangement giving Laurent formulas on the positive
cone consists of $\delta=0$, $\delta=2a$ and the following
hyperplanes
\begin{equation}\label{eq:sphmore}
       \delta=\frac{2k}{k-t}\,a,\qquad 1\le t<k\le n-1
\end{equation}
with repetitions suppressed. Every such label detects
$\delta=0,2a$. For a wall in~\eqref{eq:sphmore}, write
$(k,t)$ in coprime terms. For $0\le j\le n-1$ the label
$\lambda^{(j)}=(2^j,1^{n-1-j},0)$ detects this wall
if and only if
\[
                 k-t+1\le j\le 2n-1-k-t.
\]
In particular $j=k-t+1$ always works. For that label
the two formulas in Satake coordinates, restricted to
the wall in order of increasing $\delta/a$, equal the
canonical value plus $F_n$ and minus $F_n$, respectively.
Thus the whole spherical basis needs all these hyperplanes.
\end{theorem}
\begin{proof}
The depth changes at $\delta=0,2a$ are detected by
Theorem~\ref{th:sphfinite}. For $\delta<0$ the starting
layer is $n$. For $0<\delta<2a$ there is just the lift of
a type $C$ character from $n-1$ to $n$, with no correction.
Each interval thus has one formula per label.

Now let $\delta>2a$, so $r\le n-2$. With $V=v^{\delta-2a}$
the initial
character $P$ on $n-1$ variables is of type $C$, and
the initial polynomial is
\[
       G=\prod_{j=1}^{n-1}(Y_j+V+V^{-1})P .
\]
There is only one lift. In~\eqref{eq:lagpart} the
exponents that can change sign are $k(\delta-2a)-t\delta$
with $1\le t<k\le n-1$. This proves sufficiency of the
displayed arrangement for arbitrary $P$.

Here $k$ is an exponent index, independent of the count
in~\eqref{eq:depth}. For a fixed ratio let $(k_0,t_0)$ be
the coprime pair giving it. The pairs giving this ratio are
\[
 E=\{(d k_0,d t_0):d\in\Z_{\ge1},\ d k_0\le n-1\}.
\]
The sum of the crossing coefficients in $T_n(G)$ is
\begin{equation}\label{eq:sphequal}
 \sum_{i=1}^n\frac{P(Y_{\widehat i})}{D_i(Y)}
    \sum_{(k,t)\in E} Q_{t-1}(Y_i)
       [V^k]\prod_{l\ne i}(Y_l+V+V^{-1}).
\end{equation}
For $\lambda^{(j)}$ the character is $P=\chi^C_{(1^j)}$
by~\eqref{eq:charlab}. Write $H(s)=\prod_l(1+Y_l s+s^2)$
and $H_i(s)=H(s)/(1+Y_i s+s^2)$. The two factors involving
$P$ and $V$ are $[u^j](1-u^2)H_i(u)$ and
$[s^{n-1-k}]H_i(s)$, respectively.

Consider a single $(k,t)\in E$, allowing a common divisor.
Put $A_t(u)=u^{n+1-t}(1+u^2+\cdots+u^{2t-2})$. Then
\[
 \sum_i\frac{Q_{t-1}(Y_i)H_i(u)H_i(s)}{D_i(Y)}
   =\frac{A_t(u)H(s)-A_t(s)H(u)}{(u-s)(1-us)} .
\]
Indeed, for $P_0(x)=\prod_i(x+Y_i)$, subtract the partial
fraction expansions of $Q_{t-1}(-x)/P_0(x)$ at
$x=u+u^{-1}$ and $x=s+s^{-1}$. Use
$P_0'(-Y_i)=D_i(Y)$ and
$u^n Q_{t-1}(-u-u^{-1})=A_t(u)$.

Multiply by $1-u^2$ and extract $[u^j s^{n-1-k}]$,
expanding first in $s$. The term involving $A_t(s)$
drops out since $n+1-t>n-1-k$. The contribution of the
pair to~\eqref{eq:sphequal} is therefore
\[
 \begin{aligned}
 C_{j;k,t}
  &=[u^j s^{n-1-k}]
       \frac{u^{n-t}(1-u^{2t})H(s)}{(1-s/u)(1-us)}\\
  &=[s^{n-1-k}]H(s)
              \frac{s^{|n-t-j|}-s^{n+t-j}}{1-s^2}\\
  &=[s^{n-1-k-|n-t-j|}]H(s)
       \sum_{\ell=0}^{\min(t,n-j)-1}s^{2\ell}.
 \end{aligned}
\]
The second equality uses
$[u^b]((1-s/u)(1-us))^{-1}=s^{|b|}/(1-s^2)$.
Thus $C_{j;k,t}$ is a polynomial with nonnegative
coefficients. It is nonzero exactly when
$|n-t-j|\le n-1-k$, giving the asserted interval.
For the multiples of the coprime pair the lower endpoint
increases and the upper endpoint decreases. Their sum
$M_j=\sum_{(k,t)\in E}C_{j;k,t}$ is consequently nonzero
exactly on the interval for the coprime pair. At the
lower endpoint only that pair contributes, with value one.

Every crossing exponent changes from negative to positive
as $\delta/a$ increases. On the wall the correction
in~\eqref{eq:lagfinal} subtracts $F_n M_j$. The open
formulas restricted to the wall subtract zero and
$2F_n M_j$, respectively, for those terms. When $M_j=0$
every crossing coefficient was already zero, so the two
open formulas agree identically. This proves both directions.
\end{proof}

For $j=0,1$ there is no change above $2a$. For $n\ge3$ and $j=2$
the detected ratios are precisely $4,6,\ldots,2(n-1)$.
Among the labels $\lambda^{(j)}$, every $j$ with
$2\le j\le n-1$ and $\gcd(j-1,n-1)=1$ is indispensable
for detecting the entire list. Indeed $k=n-1$, $t=n-j$
then give a coprime pair whose interval consists of $j$
alone. In particular, if $n-1$ is prime, all $n-2$ labels
with at least two twos are needed.

\begin{example}\label{ex:sphthree}
Take $n=4$ and $\lambda=(2,2,2,0)$ near
$\delta=3a$. This is inside the region where
$r=2$, so all right cells in $\mathcal P$ are fixed.
In rank three $P=Y_1Y_2Y_3+Y_1+Y_2+Y_3$
by the Weyl formula. The pair $(3,1)$ is the
only pair in~\eqref{eq:sphequal}. Its coefficient
is $\sum_i P(Y_{\widehat i})/D_i(Y)=1$ by
interpolation in $-Y_i$.
For $2a<\delta<4a$ the answer is
\[
 \rho_4(B_\lambda)=R_4(G)-F_4
 \begin{cases}
      0&\delta<3a,\\
      1&\delta=3a,\\
      v^{2\delta-6a}+v^{6a-2\delta}&\delta>3a.
 \end{cases}
\]
In rank five, $k=4,t=1$ gives the nonintegral
ratio $8/3$ strictly between two successive
partition walls of the row. Two pairs can also give the
same wall. At $n=5$, $j=3$ and $\delta=4a$ the pairs
$(2,1)$ and $(4,2)$ contribute $e_1(Y)$ and $1$, giving
$M_3=e_1(Y)+1$. In contrast, at $n=4$ and $\delta=6a$
only $j=2$ detects the wall among the indicated labels.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=0.8cm,>=Stealth]
 \draw[->] (1.35,0)--(4.68,0) node[right] {$\delta/a$};
 \foreach \x in {2,3,4} {\draw (\x,-.09)--(\x,.09) node[below=.17cm] {$\x$};}
 \draw[very thick] (2,.2)--(2,.83);
 \draw[very thick] (4,.2)--(4,.83);
 \draw[thick,dashed] (3,.2)--(3,1.12);
 \node[above] at (3,1.13) {basis change};
 \node[above left] at (2,.83) {row wall};
 \node[above right] at (4,.83) {row wall};
\end{tikzpicture}
\caption{In rank four the parabolic row partition is constant on $2<\delta/a<4$. The spherical element indexed by $(2,2,2,0)$ changes at the interior value $3$. The solid marks indicate partition walls and the dashed mark indicates a basis wall.}\label{fig:rankfourXIII}
\end{figure}

\subsection{Walls that require a third column}\label{sub:thirdcolumn}

The witnesses in Theorem~\ref{th:sphmore} have first part two.
A further lift gives walls which none of these labels can
detect. We determine all the walls for the entire spherical
basis in an open interval just above $\delta=4a$.

\begin{theorem}[The walls just above $4a$]\label{th:thirdcolumn}
Let $n\ge5$, $s=n-2$ and $M=\lfloor(s+1)/2\rfloor$.
In the region
\begin{equation}\label{eq:thirdregion}
                 4a<\delta<\left(4+\frac{2}{s-1}\right)a
\end{equation}
the least arrangement giving Laurent formulas for the
whole spherical basis consists of exactly the $M$ walls
\begin{equation}\label{eq:thirdcolumn}
                 \delta=\left(4+\frac{2}{D}\right)a,
                 \qquad D=s,s+1,\ldots,s+M-1 .
\end{equation}
All labels with $\lambda_1\le2$ have one formula throughout
this region. For each $D$ put
\[
 h=D+2-s,\qquad b_D=M-\max\{2,h-1\}+1,\qquad
                 \lambda=(3^h,2^{s-h},0,0).
\]
For this label the two neighbouring formulas in Satake
coordinates, restricted to the wall in order of increasing
$\delta/a$, differ from the canonical value there by
$b_D F_n$ and $-b_D F_n$, respectively. Hence three is the
least first part that detects any one of these walls.

Every label detecting the wall indexed by $D$ has
$|\lambda|=\sum_i\lambda_i\ge D+s+2=2s+h$. All labels
attaining the minimum have first part three. Among
labels of width at most three the third column has
height at least $h$ if the wall is detected, with
equality only for the displayed witness.
\end{theorem}

\begin{proof}
For the comparisons work first over the reals and measure
degrees in units of $2a$. Put $x=\delta/(2a)-2$, so that
$0<x<1/(s-1)$. The index $r$ of~\eqref{eq:depth} is $s-1$.
The degrees of $v^{\delta_s},v^{\delta_{s+1}},v^{\delta_n}$
are $x,1+x,2+x$ in these units. The sign comparisons
extend to ordered weights by Theorem~\ref{th:sphfinite}.
Layer $n$ already has one formula. For layer $n-1$,
a wall in Theorem~\ref{th:sphmore} would require
$2+x=k/(k-t)$ with $k\le s+1$. Thus
$x=(2t-k)/(k-t)>0$, whence $k-t\ge s$ and
$k>2(k-t)\ge2s$, a contradiction.

Consider either of the two remaining starting layers
$d=s-1,s$. Write $P$ for the character~\eqref{eq:charlab}
in $d$ variables and $A_j=v^{\delta_j}+v^{-\delta_j}$.
For $d\le m\le n$ and a $d$-subset $I$ of $\{1,\ldots,m\}$
let $J$ be its complement and put
\[
 \Delta_{I,J}=\prod_{i\in I,\ l\in J}(Y_i-Y_l),\qquad
 H_{m,d}=\sum_{|I|=d}
  \frac{P(Y_I)}{\Delta_{I,J}}
  \prod_{i\in I}\prod_{j=s}^{m}(Y_i+A_j).
\]
The empty product is one. Such a sum with a numerator
symmetric separately in $Y_I,Y_J$ from the same polynomial
for every $I$ is integral. Indeed clearing the full
Vandermonde gives an alternating polynomial, divisible
over the coefficient ring by that Vandermonde.
Consequently the sum vanishes if the total degree in
the $Y$'s of each numerator is less than $d(m-d)$.
For the coefficient formula up to this degree see
\cite[Theorems~1--2, arXiv version]{Hiep}.

At $m=d$ we have~\eqref{eq:fullcharacter}.
For $m>d$ the substitution $Y_m=-A_m$ kills the terms
with $m\in I$ and cancels one factor per $i\in I$ in
the others. It therefore gives $H_{m-1,d}$. These
polynomials are bar invariant. For $d=s-1$ the lift
at $m=s$ has degree at most $(s-1)x<s x$. At $m=s+1$
the degree for either $d$ is at most
\[
         s(1+2x)<(s+1)(1+x)
\]
because $(s-1)x<1$. Uniqueness in
Theorem~\ref{th:evker} gives the canonical answer
through rank $s+1$.

For the final lift divide $H_{n,d}$ by $F_n$. Write
$V=v^{\delta_s}$, $W=v^{\delta_{s+1}}$, $Z=v^{\delta_n}$
and $q=n-d$. The quotient is
\begin{equation}\label{eq:twoquotient}
 \sum_{|I|=d}\frac{P(Y_I)}{\Delta_{I,J}}\,
 \frac{\displaystyle\prod_{i\in I}
   (Y_i+V+V^{-1})(Y_i+W+W^{-1})}
 {\displaystyle\prod_{l\in J}(Y_l+Z+Z^{-1})}.
\end{equation}
Keep $V,W,Z$ formally independent until the degrees are
compared. Expand the reciprocal denominator at $Z=\infty$.
For each $V^jW^kZ^{-t}$ the sum over $I$ is integral
by the same alternation argument. As in
Lemma~\ref{lem:laglift}, only a finite initial part can
have nonnegative degree. Indeed $|j|,|k|\le d$ and
$t\ge q$. For each $I$, truncation of the reciprocal
denominator at $t=s$ leaves a rational remainder of
degree at most $-(s+1)(2+x)$, as one sees by multiplying
back by the denominator. After multiplication by the
numerator the bound is
\[
             d(1+2x)-(s+1)(2+x)<0.
\]
This requires only finite Laurent comparisons.
From $H_{n,d}$ subtract $F_n$
times the nonnegative part of this expansion plus the
bar of its strictly positive part. The result is a
bar invariant lift with degree strictly less than $e_n$
and is therefore the required answer.

A change of formula requires a zero of a nonconstant
exponent
\[
             jx+k(1+x)-t(2+x).
\]
At such a zero, put $D=1/x>s-1$ and $l=2t-k$. Then
$j+t=(D+1)l$. Since $|j|\le s$ and $q\le t\le s$, we
have $-s<j+t\le2s$. This excludes $l<0$ and $l\ge2$,
while $l=0$ gives the identically zero exponent. Thus
\begin{equation}\label{eq:twoexponents}
       l=1,\qquad k=2t-1,\qquad j=D+1-t .
\end{equation}
It follows that $D$ is an integer, $D\ge s$,
$t\le M$ and $D=j+t-1\le s+M-1$. This proves sufficiency.
For each such $D$ both $j,k$ are positive and all
changing terms have the same exponent $Dx-1$.

We use total degree in $Y$ for the rest of the proof.
The numerator at~\eqref{eq:twoexponents}, before division
by $\Delta_{I,J}$, has degree at most
\begin{equation}\label{eq:twoYdegree}
       \deg P+(d-j)+(d-k)+(t-q)
              =\deg P+2d-D-q .
\end{equation}
Indeed, taking a positive power $V^j$ uses at least
$j$ factors, and likewise for $W^k$. The reciprocal
denominator starts with $Z^{-q}$ and each further
power of $Z^{-1}$ adds at most one to the degree.
For a type $C$ character of highest weight $\mu$ the
highest homogeneous part is the ordinary Schur polynomial
$s_\mu(Y)$ of degree $|\mu|$. This follows from the Weyl
alternant by dividing each row by $z_i-z_i^{-1}$ and
taking the highest powers of $Y_i$. Recall that
$d=\max\{r,\ell_0(\lambda)\}$. The highest
weight $\mu$ is $\lambda_{[s]}-(1^s)$ for $d=s$,
and $\lambda_{[s-1]}$ for $d=s-1$. In particular
the latter case includes labels with fewer than
$s-1$ positive parts. A nonzero contribution requires
the bound in~\eqref{eq:twoYdegree} to be at least $dq$.
With $\deg P=|\lambda|-s$ for $d=s$ and
$\deg P=|\lambda|$ for $d=s-1$, both cases give
\[
                       |\lambda|\ge D+s+2=2s+h .
\]
If $\lambda_1\le3$ and there are $H$ parts equal to
three, then $|\lambda|\le 2d+H$. Thus $H\ge h$ for
$d=s$ and $H\ge h+2$ for $d=s-1$. This excludes
all labels of width at most two. For $H=h$ the only
possibility is the displayed label with $s$ positive
parts, all the remaining positive parts being twos.

We give the exact coefficient at the minimum size.
Assume $|\lambda|=2s+h$. Only the top homogeneous
parts in~\eqref{eq:twoYdegree} can contribute. For
$t\ge q$, $j=D+1-t\le d$ and $k=2t-1\le d$ these
parts give the numerator
\[
 s_\mu(Y_I)\, e_{d-j}(Y_I)e_{d-k}(Y_I)
                         (-1)^{t-q}h_{t-q}(Y_J).
\]
Here $j,k$ are the exponents of $V,W$ in the quotient
and the last factor comes from the reciprocal denominator.
In the sum over $I$ we may replace $(-1)^u h_u(Y_J)$ by
$e_u(Y_I)$, since
\[
       h_u(Y_J)=\sum_{l=0}^u(-1)^l e_l(Y_I)h_{u-l}(Y).
\]
For $l<u$, taking $h_{u-l}(Y)$ outside the sum leaves
a numerator of degree less than $dq$.

For a symmetric homogeneous polynomial $f$ of degree
$dq$ in $d$ variables, the sum
$\sum_I f(Y_I)/\Delta_{I,J}$ is the coefficient of
$s_{(q^d)}$ in $f$. To see this expand in Schur
polynomials and clear the full Vandermonde. For
$s_\nu$ the resulting alternant has column exponents
$\nu_i+d-i$ for $1\le i\le d$, followed by
$q-1,\ldots,0$. These are distinct only for
$\nu=(q^d)$, when the alternant is the full Vandermonde
in the same order.

By the vertical-strip Pieri rule \cite[Ch.~I, \S5]{MacHall},
the coefficient for each $t$ therefore counts the ways of
completing $\mu$ to the rectangle $(q^d)$ by three successive
vertical strips, of sizes
\[
               d-D-1+t,\qquad d-2t+1,\qquad t-q .
\]
An empty strip is allowed. The sum of these counts over
the indicated $t$ is the coefficient of the changing power.
In particular there is no cancellation. A minimum-size
label detects the wall precisely when such a completion
exists. It then has width three, since $\mu\subseteq(q^d)$
forces $\lambda_1\le3$ in both cases.

For the proposed witness $2\le h\le M+1\le s$,
$d=s$, $q=2$ and $\mu=(2^h,1^{s-h})$. The admissible
range is
\[
              \max\{2,h-1\}\le t\le M .
\]
Each strip must extend the second column, and its
position is forced. Thus the coefficient of the changing
power is $b_D>0$.
At the wall the correction subtracts $b_D F_n$ for
these terms. Restricted to the wall, the lower open
formula subtracts nothing for them and the upper one
subtracts $2b_D F_n$. This proves the two differences
and the necessity of each wall.
\end{proof}

There is also a direct count for any minimum-size candidate.
Take $|\lambda|=2s+h$, $\lambda_1=3$ and suppose that
$d=\max\{s-1,\ell_0(\lambda)\}$ is $s$ or $s-1$.
Rotate the complement of $\mu$ in $(q^d)$ through $180$ degrees
and transpose it. Write the resulting partition as
$(R,B,p)$, padding with zeros. Thus $R=d-H$ for $H$ parts
of size three, and $p$ is the number of zero parts among
the first $d$ parts of $\lambda$. For an admissible $t$
put
\[
        (x,y,z)=(t-q,d-2t+1,d-D-1+t).
\]
A completion corresponds to adding three horizontal strips
of these sizes, in this order, to the empty partition.
After two strips the shape is $(x+y-i,i)$ with
$0\le i\le\min(x,y)$. The last strip requires
$R\ge x+y-i\ge B\ge i\ge p$. Hence the coefficient for
$t$ counts the integers in
\[
       [\,\max(p,x+y-R),\;\min(x,y,B,x+y-B)\,] .
\]
Since $x+y+z=R+B+p$, we have $x+y-B=R+p-z$ and
$x+y-R=B+p-z$. Comparing the two lower bounds with
the four upper bounds now shows that the interval is
nonempty precisely when all three sizes lie in $[p,R]$.

\begin{example}\label{ex:stripminima}
For $n=5$ the two walls in $4a<\delta<5a$ occur at
$9a/2$ and $14a/3$. For $\delta=9a/2$ the label is
$(3,3,3,0,0)$ and the changing term has
$(j,k,t)=(3,3,2)$ and exponent $4\delta-18a$
in the original units. For $\delta=14a/3$ the label is
$(3,3,2,0,0)$, with $(j,k,t)=(2,3,2)$.
For $n=7$ both $(5,3,2)$ and $(4,5,3)$ contribute
at $\delta=13a/3$, so each one-sided difference
has coefficient of absolute value two.

The minimum size can also be achieved with fewer than
$s-1$ positive parts. Take $n=11$, $s=D=9$ and $h=2$.
For $\lambda=(3^6,2,0^4)$ the size is $20$, the starting
layer is $d=8$ and $q=3$. The rectangle $(3^8)$ lacks
one box in row seven and three in row eight. For $t=3$
the third strip is empty, which prevents completion of
row eight. For $t=4$ the strip sizes are $2,1,1$,
and there is just one way to fill the four boxes.
These are all admissible values of $t$. Thus this label
also detects the wall, with coefficient one.

In fact eight labels of size $20$ detect this wall.
Their width is three, so there are at least seven positive
parts and the starting layer bounds their number by nine.
Writing $u$ for the number of ones and omitting trailing
zeros, the size equation gives the remaining possibilities
\[
 \begin{aligned}
  (3^{u+2},2^{7-2u},1^u)&\qquad (0\le u\le3),\\
  (3^{u+4},2^{4-2u},1^u)&\qquad (0\le u\le2).
 \end{aligned}
\]
Summing the interval counts over $t=2,\ldots,5$ for the
first family and $t=3,4$ for the second gives coefficients
$4,6,6,4$ and $2,3,1$, respectively.
\end{example}

\end{document}